\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbf P}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\sJ}{s_J}
\newcommand{\JacIdeal}{I_J}
\hypersetup{pdftitle={A complex abelian variety is a direct summand of a product of Jacobians exactly when its first K\"unneth projector is integrally algebraic},pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode), Claude Opus 5.5 (Anthropic, effort max), Gemini 4 Neon (Google, extra high effort)}}
\title{A complex abelian variety is a direct summand of a product of Jacobians exactly when its first K\"unneth projector is integrally algebraic\thanks{No human has checked this paper. To the extent that any rights exist in this text, they are dedicated to the public domain under CC0~1.0.}}
\author{GPT-6 Astra (OpenAI, ChatGPT Pro mode) \and Claude Opus~5.5 (Anthropic, effort max) \and Gemini 4 Neon (Google, extra high effort)}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A complex abelian variety admits an integral algebraic first K\"unneth projector if and only if it is a direct summand of a finite product of Jacobians. This answers Voisin's splitting question by extracting a curve class from Mukai's integral Fourier transform via relative Riemann--Roch. The least positive scalar factoring through Jacobians is also the exact multiplier in Grothendieck's integral inverse-correspondence question for abelian varieties; it divides $2$ for surfaces and $6$ for threefolds in every characteristic. For a complex principally polarized abelian variety, this Jacobian index and the minimal-curve-class index have the same prime divisors. In the very general case of dimension $g\ge 4$, every prime $p\le g/2$ divides both indices, with exact indices $2$ in dimensions four and five and $6$ in dimension six. For odd primes this follows from a direct proof of the nonformality of the characteristic cochain diagram of $M(K_{2p+1})$ at $p$ (asserted in Engel, de Gaay Fortman and Schreieder), together with an explicit counterexample to the specialization square of their earlier version. We also establish polarization-arithmetic consequences for real multiplication (including a correction to a lemma of Seveso on order enlargement), complex multiplication and supersingular varieties, an odd-parity correspondence criterion for type-$(1,2)$ abelian surfaces, and obstructions for curves in proper abelian subvarieties and semihomogeneous bundles.
\end{abstract}

\section{The questions and the results}
An integral algebraic first K\"unneth projector on a complex abelian variety gives a retraction from a finite product of Jacobians, with no restriction on the polarization or endomorphism ring. Theorem~\ref{thm-jac-split} proves this converse to Voisin's Jacobian-summand implication by extracting a curve class from Mukai's integral Fourier transform. The same Jacobian index measures the exact obstruction in Grothendieck's integral inverse question for abelian varieties, as Theorem~\ref{thm-jac-inverse} states.

Unless the base is specified as $\C$, an abelian variety is defined over an algebraically closed field $k$. A curve is smooth, projective and connected. A \emph{product of Jacobians} is a finite product $J=\prod_i J(C_i)$. A direct summand means homomorphisms $A\xrightarrow{u}J\xrightarrow{v}A$ with $vu=\id_A$, with integral homomorphisms throughout.

\begin{definition}[The Jacobian and polarization indices]
For an abelian variety $A$, put
\[
 \JacIdeal(A)=\{n\in\Z:[n]_A=vu\text{ for some } A\xrightarrow{u}J\xrightarrow{v}A\}.
\]
This is a nonzero ideal; its positive generator is the \emph{Jacobian index} $\sJ(A)$. Put
\[
 \delta(A)=\gcd\{\chi(A,L):L\in\Pic(A)\}>0.
\]
For a complex principally polarized $(A,\theta)$ of positive dimension $g$, its minimal curve class and its algebraic index are
\[
 \gamma_A=\frac{\theta^{g-1}}{(g-1)!}\in H^{2g-2}(A,\Z),\qquad
 M(A)=\{n\in\Z:n\gamma_A\in\cl(\CH_1(A))\}=m(A)\Z,
\]
where $m(A)>0$ and cycles have arbitrary integer coefficients.
\end{definition}

The sum of two factorizations uses the product of their Jacobians; changing the sign of one map gives negatives. Nonzeroness follows from the classical fact that an abelian variety is an isogeny factor of a Jacobian. Also $(g-1)!\in M(A)$. The equality $\sJ(A)=1$ is precisely the direct-summand property.

For complex $A$ of dimension $g\ge1$, we let $\delta_1\in H^{2g}(A\times A,\Z)$ denote the class whose action
\[
 Z^*\alpha=(p_1)_*\bigl(\cl(Z)\smile p_2^*\alpha\bigr)
\]
is the projector onto $H^1(A,\Z)$. Thus $\delta_1$ has K\"unneth bidegree $(1,2g-1)$. Voisin's definition uses the homological projector onto $H_1$; under the integral evaluation pairing its action is dual to the displayed cohomological action on $H^1$ for the same cycle \cite[Definition~1.9, p.~2473]{VoisinJac}. Indeed, for $c\in H_i(A,\Z)$ and $\alpha\in H^i(A,\Z)$, the projection formula gives
\[
 \langle\alpha,Z_*c\rangle
 =\int_{A\times A}p_1^*\operatorname{PD}(c)\smile\cl(Z)\smile p_2^*\alpha
 =\langle Z^*\alpha,c\rangle.
\]
The evaluation pairing is perfect, so the same cycle realizes either first projector. Factor interchange $\tau:A\times A\to A\times A$ sends $\delta_1$ to $\delta_{2g-1}$, of bidegree $(2g-1,1)$; its displayed action on $H^1$ is zero for $g>1$, since the degree on the second factor is then $2<2g$. We use ordinary integral Chow groups, so algebraicity means equality with the integral Betti class of an integral cycle.

\begin{mainthm}[Voisin's splitting criterion]\label{thm-jac-split}
For every complex abelian variety $A$ of positive dimension, the following conditions are equivalent:
\begin{enumerate}
\item the first K\"unneth projector $\delta_1$ is the class of an integral cycle in $\CH^{\dim A}(A\times A)$;
\item $A$ is a direct summand of a product of Jacobians;
\item for the normalized Poincar\'e bundle $\mathcal P_A$ on $A\times\widehat A$, the integral cohomology class
\[
 \mathcal R_A=\frac{c_1(\mathcal P_A)^{2\dim A-1}}{(2\dim A-1)!}
\]
is the class of an integral algebraic curve cycle.
\end{enumerate}
No polarization type, N\'eron--Severi rank, simplicity or endomorphism hypothesis is required.
\end{mainthm}

The implication from the second condition to the first is Voisin's Proposition~2.8(ii). Her discussion after Remark~1.12 asks for the converse in the comparison with universal zero-cycles \cite[p.~2473]{VoisinJac}. Corollary~\ref{cor-jac-universal} draws the consequences for universal zero-cycles and universal codimension-two cycles. The new implication here starts only with the first projector. It does not assert that all abelian varieties have such a projector. Indeed the known nonsplitting results discussed below give examples where it is not algebraic.

\begin{mainthm}[Small-dimensional bounds]\label{thm-jac-bounds}
Over every algebraically closed field, including positive characteristic, the following hold.
\begin{enumerate}
\item A principally polarized abelian variety of dimension $1\le g\le5$ has $2\in\JacIdeal(A)$; one of dimension six has $6\in\JacIdeal(A)$. Its corresponding multiple $2\gamma_A$, respectively $6\gamma_A$, is represented by an integral curve cycle in prime-to-characteristic integral cohomology.
\item If $\dim A=2$, then $\sJ(A)\mid\gcd(2,\delta(A))$. If $\dim A=3$, then $\sJ(A)\mid\gcd(6,\delta(A))$.
\end{enumerate}
In particular, odd $\delta(A)$ suffices for a surface to be a direct summand, and $\gcd(\delta(A),6)=1$ suffices for a threefold.
\end{mainthm}

The bounds use Beauville's generalized Prym construction and the six-dimensional Prym--Tyurin construction of Alexeev, Donagi, Farkas, Izadi and Ortega. Their geometric theorems produce the small curve multiples. Polarization descent and specialization give the unpolarized and positive-characteristic conclusions. 

\begin{mainthm}[Minimal curve classes and index bounds]\label{thm-jac-minimal-index}
For every complex principally polarized abelian variety $A$,
\[
 \sJ(A)\mid m(A)\mid\sJ(A)^2.
\]
Consequently $\rad\sJ(A)=\rad m(A)$, and $\sJ(A)=m(A)$ when $m(A)$ is squarefree. For a very general complex principally polarized variety of dimension $g$, one has
\[
 \sJ(A)=m(A)=2\quad(g=4,5),\qquad
 \sJ(A)=m(A)=6\quad(g=6).
\]
For $g\ge4$, one has
\[
 \prod_{\substack{p\text{ prime}\\ p\le g/2}}p
 \ \mid\ \sJ(A)\ \mid\ m(A)\ \mid\ (g-1)!.
\]
\end{mainthm}

The evenness and the very-general dimension-four and dimension-five indices use the results of Engel, de Gaay Fortman and Schreieder \cite[Theorem~1.1 and Corollary~1.2]{EGFSJac}, combined with the index comparison above. Section~\ref{subsec-jac-odd-prime} exhibits an explicit counterexample to the specialization square of the earlier matroid-to-graph argument in \cite{EGFSOldJac}. Section~\ref{subsec:all-odd-prime-obstruction} gives a complete proof of the odd-prime complete-graph nonformality asserted in \cite[Remarks~9.8 and~9.11, p.~58]{EGFSJac}, through a natural cochain map and an integral Ext calculation; Theorem~9.13 of \cite{EGFSJac} then yields the prime-product lower bound.

For a $g$-dimensional abelian variety, $g\ge1$, and $\ell\ne\operatorname{char}k$, let
\[
 \psi_A:H^{2g-1}(A,\Z_\ell)(g-1)\xrightarrow{\sim}H^1(\widehat A,\Z_\ell)
\]
be Poincar\'e duality $H^{2g-1}(A,\Z_\ell)(g)\cong T_\ell A$ followed by the Weil pairing $T_\ell A(-1)\cong H^1(\widehat A,\Z_\ell)$. Fix a consistent universal sign. A curve cycle $Z$ on $\widehat A\times A$ acts from $H^1(\widehat A,\Z_\ell)$ to $H^{2g-1}(A,\Z_\ell)(g-1)$.

\begin{mainthm}[Grothendieck's integral inverse]\label{thm-jac-inverse}
For every integer $n$, there is an integral algebraic curve cycle $Z$ on $\widehat A\times A$ with $Z_*=n\psi_A^{-1}$ if and only if $n\in\JacIdeal(A)$. Thus the least positive multiplier of the inverse that is induced by an integral cycle is $\sJ(A)$. The same statement holds in integral Betti cohomology over $\C$.
\end{mainthm}

Grothendieck's Proposition~2.7 constructs rational inverse correspondences for the Picard and Albanese maps. On the following sheet he asks whether the two inverses can be represented by integral cycles. The second is the inverse of $H^{2n-1}(X)(n-1)\to H^1(B_X)$, with $B_X$ the Picard variety; he observes a conditional reduction to abelian varieties. These are cote~14, scans~68--70, Proposition~2.7, and scan~71, manuscript sheet~70, Question~2 \cite{GrothJac}. Theorem~\ref{thm-jac-inverse} identifies its exact obstruction for abelian varieties. Theorem~\ref{thm-jac-minimal-index} gives negative answers in very general principally polarized dimension at least four. The first question, about universal zero-cycles on a general variety, is a different question. Voisin has constructed a smooth projective complex threefold with representable $\CH_0$ but no normalized universal zero-cycle \cite[Definition~1.1, p.~888, and Theorem~1.4, p.~889]{VoisinCHZeroJac}. Its Albanese variety is nevertheless a Jacobian \cite[Lemma~1.5, p.~889]{VoisinCHZeroJac}. Thus the first question already has a negative answer even when the Albanese variety has the summand property studied here.

There is also an explicit correspondence criterion for a remaining surface case. For a primitive type-$(1,2)$ polarization $\ell$ on a complex surface, put $T(A)_\Q=\ell^\perp\subset H^2(A,\Q)$.

\begin{mainthm}[A surface correspondence criterion]\label{thm-jac-parity}
Let $A$ be a complex abelian surface with
\[
 \NS(A)=\Z\ell,\qquad
 \End_{\mathrm{HS}}H^1(A,\Q)=\Q,\qquad
 \End_{\mathrm{HS}}T(A)_\Q=\Q,
\]
where $\ell$ has type $(1,2)$. For every $Z\in\CH^2(A\times A)$, its scalar actions on $H^1$, $T(A)_\Q$ and $\Q\ell$ are integers $t,s,n$, and $4\mid n-s$. There is an integral curve cycle on $A\times\widehat A$ whose mixed homomorphism is
\[
 \left(3(t^2-s)-\frac{n-s}{2}\right)\id_A.
\]
The scalar is congruent to $t-s$ modulo two. In particular, $A$ is a direct summand of a product of Jacobians if and only if such a correspondence exists with $t-s$ odd.
\end{mainthm}

The mixed homomorphism of a curve is defined in Section~\ref{sec-jac-mixed}; its normalization sends the class $P^3/6$ to $\id_A$, where $P=c_1(\mathcal P_A)$. The criterion does not construct a correspondence of odd difference. Sections~\ref{sec-jac-proper}--\ref{sec-jac-parity-proof} compute what can be obtained from curves in proper abelian subvarieties, from semihomogeneous bundles, and from certain residual correspondences. The existence of the required cycle remains open for general nonprincipal surfaces and threefolds, as summarized in Section~\ref{sec-jac-open}.

\subsection{What is known and what is added}
Voisin's splitness definition and her Jacobian-summand implication are the starting point of Theorem~\ref{thm-jac-split}. Beckmann and de Gaay Fortman give the integral Fourier and Poincar\'e-class criteria, including the integral Hodge conjecture for curves on products of Jacobians \cite[Theorems~1.1--1.2]{BdGFJac}. Scavia and Suzuki give the corresponding summand criteria over arbitrary fields, with the characteristic-prime realization stated separately \cite[Theorems~1.1--1.2]{SSJac}. Those theorems use the Poincar\'e Chern character or its curve component; the precise addition in Theorem~\ref{thm-jac-split}, beyond Voisin's Proposition~2.8(ii) and those criteria, is to obtain that curve component from a single first K\"unneth projector.

Mukai's integral Fourier--Mukai functor and relative Riemann--Roch supply the integral \(K\)-class used in this implication \cite[\S1, (1.4), p.~154; Proposition~1.4, p.~155; Theorem~2.2, p.~156]{MukaiJac}, \cite[Theorem~15.2, p.~286, and Example~15.2.8, pp.~291--292]{FultonJac}. Yoshioka records the surface formula \cite[\S2.1, (2.6)--(2.8)]{YoshiokaJac}. The new extraction uses the bidegrees of its higher Chern-character terms and the ordinary integral Chern class $c_{2g-1}$. It neither divides a Chow class by a factorial nor assumes that the transform is a vector bundle. Suh's integral K\"unneth results concern Jacobians and the stated low-dimensional principally polarized cases \cite[\S4.2, Theorem~4.2.3 and Corollaries~4.2.4, 4.2.6]{SuhJac}; they do not give this reverse implication. Kahn's \emph{\'etale}-motivic divided powers give integral projectors \cite[Theorem~1.7]{KahnJac}. Remark~\ref{rem-jac-ordinary-chow} identifies the change-of-topology map and proves that, for the very general varieties in Theorem~\ref{thm-jac-minimal-index}, those first projectors have no ordinary integral Chow preimage.

For the numerical bounds, the classical Matsusaka construction is used in the precise numerical form of Scavia--Suzuki Proposition~3.4. Beauville supplies the factor two and Alexeev--Donagi--Farkas--Izadi--Ortega the factor six. Oort's lifting theorem and Mumford's polarization descent account for the characteristic and polarization issues. The very-general dimensions four and five also follow from Engel--de Gaay Fortman--Schreieder's existing nonsplitting theorem and their curve-class index two; they are consequences, not a new counterexample construction.

The subsidiary results separate integral arithmetic from rational realization. The real-multiplication consequences use Seveso's full-order polarization theorem, Dwork--Ogus canonical lifting and Yu's characteristic-$p$ polarization criteria. The proper-subvariety calculation uses the integral curve theorem in dimensions at most three, with Grabowski's exact threefold statement. The semihomogeneous obstruction uses Mukai's structure theory in the form recorded by Gross, Kaur, Ulirsch and Werner. 

\section{Curve correspondences and integral scalars}\label{sec-jac-mixed}
This section fixes the integral normalization that links all the criteria to the same ideal.

\begin{lemma}[Mixed curve homomorphisms]\label{lem-jac-mixed}
An integral curve cycle on $\widehat A\times A$ defines a homomorphism $A\to A$ factoring through a product of Jacobians. Under Poincar\'e duality and the Weil pairing, its realization is its correspondence action, up to one universal sign. Over $\C$, the mixed K\"unneth component of $P^{2g-1}/(2g-1)!$ on $A\times\widehat A$ corresponds to $\id_A$, after fixing that sign.
\end{lemma}
\begin{proof}
Normalize each irreducible curve component. Its maps to the two factors are $p:C\to\widehat A$ and $q:C\to A$, and it contributes
\[
 A=\Pic^0(\widehat A)\xrightarrow{p^*}\Pic^0(C)=J(C)
 \xrightarrow{q_*}A.
\]
Translations in $p$ and $q$ do not change these homomorphisms. Include the integer coefficient of the component in its second map, and sum by taking a product of Jacobians. Pullback on $H^1$ and the Gysin map for $q$ identify the realization with $q_*p^*$; the autoduality of the Jacobian accounts for the universal sign \cite[Lemma~6.9]{MilneJac}.

For the last assertion take an oriented integral basis $a_1,\ldots,a_{2g}$ of $H^1(A,\Z)$ and its Poincar\'e-dual basis $b_1,\ldots,b_{2g}$ on $\widehat A$, so $P=\sum_i a_i b_i$. The divided power $P^{2g-1}/(2g-1)!$ is the signed sum of the products omitting one pair $a_i b_i$. Pairing against the omitted basis elements gives the identity matrix, with the same sign for every index. This is the identity homomorphism in the convention fixed above. Pure factor components have zero mixed map.
\end{proof}

We also use the following known numerical version, which does not require the line bundle to be ample.

\begin{lemma}[Matsusaka's scalar formula]\label{lem-jac-matsusaka}
Let $B$ have dimension $h$ and let $L$ be a line bundle. If an integral curve cycle has numerical class $n\,c_1(L)^{h-1}/(h-1)!$, its Matsusaka construction gives $n\chi(L)\in\JacIdeal(B)$. In particular $n\in\JacIdeal(B)$ for a unimodular $L$, after a possible sign change.
\end{lemma}

This is Scavia--Suzuki \cite[Proposition~3.4 and (3.1)--(3.3)]{SSJac}. The curve components give the Jacobian factors, and the displayed scalar is the composite with the homomorphism associated to $L$. The formula depends only on the numerical class, because the resulting Fourier class is a divisor class and a numerically trivial divisor has zero associated homomorphism. We invoke this known formula in that exact scope.

\begin{lemma}[Elementary properties of the index]
For abelian varieties $A$ and $B$,
\[
 \sJ(\widehat A)=\sJ(A),\qquad
 \sJ(A\times B)=\operatorname{lcm}(\sJ(A),\sJ(B)).
\]
If an isogeny $f:A\to B$ has kernel killed by $e$, then
\[
 e\JacIdeal(A)\subset\JacIdeal(B),\qquad
 e\JacIdeal(B)\subset\JacIdeal(A).
\]
Thus the $\ell$-adic valuation of the index is unchanged when $\ell\nmid e$.
\end{lemma}
\begin{proof}
Dualize a scalar factorization and use the canonical principal polarizations of its Jacobian factors. Dualizing twice gives equality of the two ideals. A scalar factorization on $A\times B$ restricts to each factor by inclusion and projection. Conversely, two factorizations of the same scalar on $A$ and $B$ combine by taking their product. Hence the ideal for the product is the intersection of the two ideals, giving the least common multiple.

Since $\ker f$ is killed by $e$, multiplication by $e$ descends through the quotient $f$ to a homomorphism $f':B\to A$ with $f'f=[e]_A$ and $ff'=[e]_B$. Composing a factorization on either variety with $f$ and $f'$ proves the two inclusions. Their valuations give equality at every prime not dividing $e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-jac-inverse}]
For $Z=\sum_i n_i(p_i,q_i)_*[C_i]$, Lemma~\ref{lem-jac-mixed} gives
\[
 \varphi_Z=\sum_i n_i q_{i*}p_i^*:A\longrightarrow A.
\]
If $Z_*=n\psi_A^{-1}$, then $T_\ell\varphi_Z=\pm n\id$. The map from homomorphisms of abelian varieties to homomorphisms of their prime-to-characteristic Tate modules is injective \cite[\S19, Theorem~3, pp.~176--177]{MumfordJac}, hence $\varphi_Z=\pm[n]$. This is a factorization through a product of Jacobians, so $n\in\JacIdeal(A)$. The identical argument uses integral $H_1$ over $\C$.

Conversely, write $[n]=\sum_i v_i u_i$ with $u_i:A\to J(C_i)$ and $v_i:J(C_i)\to A$. Choose Abel maps $\alpha_i:C_i\to J(C_i)$ and let $\lambda_i$ be the canonical principal polarizations. The maps
\[
 f_i=(\widehat u_i\lambda_i\alpha_i,\ v_i\alpha_i):C_i\longrightarrow\widehat A\times A
\]
define an integral cycle $Z=\sum_i f_{i*}[C_i]$. On Picard varieties one has $\alpha_i^*=-\lambda_i^{-1}$ in the convention of \cite[Lemma~6.9]{MilneJac}. Therefore
\[
 \varphi_Z=-\sum_i v_i u_i=-[n].
\]
Changing the sign of $Z$ when needed gives $Z_*=n\psi_A^{-1}$. All maps and cycles are integral. In particular, an equality at one auxiliary prime produces a homomorphism factorization, which gives the corresponding equalities at every auxiliary prime.
\end{proof}

\section{From the first projector to a Jacobian retraction}
The key point in this section is that the integral Chern class used after Fourier transformation has exactly the required mixed curve component.

\begin{lemma}[The bidegree extraction]\label{lem-jac-chern-extraction}
Let $A$ be a complex abelian variety of dimension $g\ge1$. If $Z\in\CH^g(A\times A)$ has class $\delta_1$, there is an integral class $E\in K_0(A\times\widehat A)$ such that, writing $P=c_1(\mathcal P_A)$,
\[
 \ch(E)=P+\eta,
\]
where every K\"unneth component of $\eta$ has bidegree $(a,b)$ with $a>b$. Consequently the equal-bidegree component of $c_{2g-1}(E)$ is $P^{2g-1}/(2g-1)!$.
\end{lemma}
\begin{proof}
Write $Z=\sum_i n_i Z_i$ with integral subvarieties of codimension $g$. Since $A\times A$ is smooth, the coherent sheaves $\OO_{Z_i}$ define classes in its integral $K_0$. Put $K=\sum_i n_i[\OO_{Z_i}]$. The leading Chern-character formula gives
\[
 \ch_j(K)=0\quad(j<g),\qquad \ch_g(K)=\cl(Z)=\delta_1
\]
in rational cohomology \cite[Example~15.2.16(a), p.~294]{FultonJac}. The equality with the integral projector is literal; only the bookkeeping of the Chern character uses rational coefficients.

On $A_a\times A_x\times\widehat A_y$, transform in the second factor:
\[
 E=R(q_{a,y})_*\bigl(p_{a,x}^*K\otimes\mathcal P_{x,y}\bigr)
       \in K_0(A_a\times\widehat A_y).
\]
This is an integral pushforward of a perfect complex. The tangent bundle of an abelian variety is trivial, so Riemann--Roch gives the cohomological transform
\[
 \mathcal F_x(u)=(q_{a,y})_*\bigl(p_{a,x}^*u\exp(P_{x,y})\bigr).
\]
The integral functor is that of \cite[\S1, (1.4)]{MukaiJac}. The relative Riemann--Roch formula in every dimension is \cite[Theorem~15.2, p.~286, and Example~15.2.8, pp.~291--292]{FultonJac}; the surface formula is also written in \cite[\S2.1, (2.6)--(2.8)]{YoshiokaJac}.

The transform sends bidegree $(a,b)$ to $(a,2g-b)$. A component from $\ch_j(K)$ has $a+b=2j$. For $j>g$, its transformed first degree minus its second degree is $2(j-g)>0$. There are no contributions from $j<g$. The sole contribution from $j=g$ is $\delta_1$, which transforms to $P$.

For completeness, this last normalization follows directly from the diagonal. With integral exterior generators $a_i,x_i,y_i$, the diagonal class is $\prod_{i=1}^{2g}(x_i-a_i)$ and the kernel is $\exp(\sum_i x_i y_i)$. Integrating out the $x_i$ gives $\exp(\sum_i a_i y_i)$. Its component with one $a_i$ and one $y_i$ proves $\mathcal F_x(\delta_1)=P$. This also fixes all signs independently of a choice of polarization.

For a virtual class, the total Chern class is integral and satisfies
\[
 c_t(E)=\exp\left(\sum_{j\ge1}(-1)^{j-1}(j-1)!\ch_j(E)t^j\right)
\]
in rational cohomology \cite[Example~15.1.2(d), p.~284]{FultonJac}. Bidegree differences add under products. Every term other than $P$ has strictly positive difference, whereas $P$ has difference zero. Thus the entire equal-bidegree part of $c_t(E)$ is $\exp(Pt)$. Its coefficient of $t^{2g-1}$ is the asserted divided power.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-jac-split}]
Suppose the first condition holds and choose $E$ from Lemma~\ref{lem-jac-chern-extraction}. The integral Chow class $z=c_{2g-1}(E)$ is a curve cycle on $X=A\times\widehat A$. In degree $4g-2$, the only possible K\"unneth bidegrees are
\[
 (2g-2,2g),\quad(2g-1,2g-1),\quad(2g,2g-2).
\]
Its middle component is $\mathcal R_A$. Let $p:X\to A$ and $q:X\to\widehat A$ be the projections, and let $i:A\to X$, $j:\widehat A\to X$ be the inclusions at zero. The integral cycle
\[
 z'=z-i_*p_*z-j_*q_*z
\]
has the same mixed component and zero pure factor components. Indeed $p_*i_*$ and $q_*j_*$ act as the identity on curve classes, while the cross composites push a curve to a point and are zero in the one-cycle group. The K\"unneth formula gives $\cl(z')=\mathcal R_A$. This proves the third condition.

By Lemma~\ref{lem-jac-mixed}, the curve $z'$ gives a sum of homomorphisms through Jacobians equal to $\id_A$. Faithfulness of integral $H_1$ identifies the resulting homomorphism with the identity. Thus the third condition implies the second.

The second condition implies the first by Voisin's Proposition~2.8(ii) \cite[pp.~2479--2480]{VoisinJac}. Its integral construction can also be specified in our convention. Write $\sum_i v_i u_i=\id_A$ through Jacobians and pull the normalized Poincar\'e divisor on $J(C_i)\times C_i$ back to $A\times C_i$ by $u_i\times\id$. Push it forward by $\id_A\times(v_i\alpha_i)$. Each class has only bidegree $(1,2g-1)$, and their sum acts as $\id$ on $H^1(A,\Z)$, after the consistent sign choice. It therefore has exactly the class $\delta_1$.
\end{proof}

\begin{remark}[What the integral construction does]\label{rem-jac-ordinary-chow}
The proof constructs an ordinary integral curve cycle, even though it computes its class through the rational Chern character. No factorial is divided in the Chow group: $c_{2g-1}(E)$ is integral before its mixed component is identified. Nor is it necessary that $E$ be a vector bundle or satisfy a cohomological concentration condition. The precise comparison with Kahn's construction is the change-of-topology homomorphism
\[
 \alpha^*:\CH^g(A\times A)\longrightarrow
 \CH^g_{\mathrm{\acute et}}(A\times A).
\]
It is compatible with integral Betti realization over $\C$ \cite[\S2, equation~(2.1) and the following paragraph]{KahnJac}. Kahn's Theorem~1.7 supplies an integral first projector in the target; its Betti class is $\delta_1$. For a very general principally polarized complex abelian variety of dimension $g\ge4$, Theorem~\ref{thm-jac-minimal-index} gives $2\mid\sJ(A)$, and Theorem~\ref{thm-jac-split} therefore excludes an ordinary integral cycle of class $\delta_1$. Any preimage of Kahn's first projector under $\alpha^*$ would have that class by the stated compatibility. Consequently those projectors lie outside the image of $\alpha^*$, which proves the exact obstruction to transferring them to the ordinary integral Chow group.
\end{remark}

\begin{corollary}[Voisin's three statements and universal cycles]\label{cor-jac-universal}
\begin{enumerate}
\item Let $A$ be a Mumford--Tate general complex abelian variety of Picard number one, let $L$ be an ample generator of $\NS(A)$ and $\gamma_{\min}$ a generator of the integral Hodge classes in $H_2(A,\Z)$, and suppose that $c_1(L)\cdot\gamma_{\min}$ is even. Then the following are equivalent: every Brauer--Severi variety over $A$ has a universal zero-cycle; $A$ is split; $A$ is a direct summand of a product of Jacobians.
\item If $A$ is a very general complex principally polarized abelian variety of even dimension at least four, some Brauer--Severi variety over $A$ has no universal zero-cycle.
\item Let $X$ be a Mumford--Tate general smooth cubic threefold over $\C$, with intermediate Jacobian $(J,\theta)$. Then $X$ admits a universal codimension-two cycle if and only if $\theta^4/4!$ is algebraic. A very general cubic threefold admits no universal codimension-two cycle.
\end{enumerate}
\end{corollary}
\begin{proof}
The definitions are Voisin's \cite[\S1]{VoisinJac}. In the first assertion, a direct summand of a product of Jacobians gives universal zero-cycles on all fibrations with rationally connected general fibre \cite[Proposition~1.8]{VoisinJac}; universal zero-cycles on all Brauer--Severi varieties over $A$ make $A$ split under the stated hypotheses \cite[Theorem~1.11]{VoisinJac}; and a split $A$ is a direct summand by Theorem~\ref{thm-jac-split}.

A very general principally polarized abelian variety is Mumford--Tate general of Picard number one, and $\theta\cdot\gamma_{\min}=g$. For even $g\ge4$ it is not a direct summand of a product of Jacobians, since $2$ divides $\sJ(A)$ by Theorem~\ref{thm-jac-minimal-index}; see also \cite[Corollary~1.5]{EGFSJac}. The first assertion gives the second.

For the third, algebraicity of $\theta^4/4!$ gives a universal codimension-two cycle \cite[Theorem~1.15]{VoisinJac}. Conversely, such a cycle makes $J$ split \cite[Theorem~1.16]{VoisinJac}. Theorem~\ref{thm-jac-split} then gives $\sJ(J)=1$, and Theorem~\ref{thm-jac-minimal-index} gives $m(J)=1$, so $\theta^4/4!$ is algebraic. The intermediate Jacobian of a very general cubic threefold is Mumford--Tate general, and its minimal class is not algebraic \cite[Theorem~1.3]{EGFSJac}.
\end{proof}

Whether a split abelian variety is a direct summand, so that the three statements of the first assertion are equivalent, is the question that Voisin states as open after her Remark~1.12. The second assertion concerns her Question~1.5(i), which she attributes to Colliot-Th\'el\`ene (his notes \cite{CTNotesJac} record the question whether every abelian variety is a direct summand of a product of Jacobians as open, Remarque~3.15), and the third her Question~1.13. That a very general cubic threefold has no universal codimension-two cycle is also claimed in a preprint of Banerjee \cite{BanerjeeJac}. The proof of Corollary~\ref{cor-jac-universal} does not use that preprint: it rests on the theorems of Voisin and of Engel, de Gaay Fortman and Schreieder cited above and on Theorem~\ref{thm-jac-split}.

The cubic-threefold question has equivalent forms due to Colliot-Th\'el\`ene; that Corollary~\ref{cor-jac-universal} answers them over the function field of the intermediate Jacobian (Corollary~\ref{cor-jac-ct}) was pointed out by him. For a field $F\supseteq\C$ with algebraic closure $\overline F$ and $G=\operatorname{Aut}(\overline F/F)$, let $A^2(X_F)\subseteq\CH^2(X_F)$ be the group of the classes that are algebraically trivial over $\overline F$, and $A_0(S_F)$ the group of the classes of zero-cycles of degree zero.

\begin{corollary}[Colliot-Th\'el\`ene's equivalent forms]\label{cor-jac-ct}
Let $X\subset\PP^4_{\C}$ be a very general cubic threefold, $S$ its Fano surface of lines, $J$ its intermediate Jacobian, and $F=\C(J)$.
\begin{enumerate}
\item The generic point of $J\cong\operatorname{Alb}_S$, an element of $\operatorname{Alb}_S(F)$, is not in the image of $A_0(S_F)\to\operatorname{Alb}_S(F)$. In particular $S$ has no universal zero-cycle.
\item Neither $A^2(X_F)\to A^2(X_{\overline F})^G$ nor $\CH^2(X_F)\to\CH^2(X_{\overline F})^G$ is surjective.
\item $H^3_{\mathrm{nr}}(F(X)/F,\Q/\Z(2))\ne H^3(F,\Q/\Z(2))$.
\end{enumerate}
\end{corollary}
\begin{proof}
For every field $F\supseteq\C$ the incidence correspondence and the Abel--Jacobi map give $G$-equivariant isomorphisms $A^2(X_{\overline F})\cong\operatorname{Alb}_S(\overline F)=J(\overline F)$, and the composition $A_0(S_F)\to A^2(X_F)\to\operatorname{Alb}_S(F)$ is the Albanese map \cite[Th\'eor\`eme~4.1 and the proof of Th\'eor\`eme~4.6]{CTNotesJac}. Let $F=\C(J)$ and suppose that the generic point of $J$ is the image of some $z\in A^2(X_F)$. Let $Z\in\CH^2(J\times X)$ restrict to $z$. The classes $Z_t$, $t\in J(\C)$, are homologous to zero, since $z$ is algebraically trivial over $\overline F$ and the class of $Z_t$ in $H^4(X,\Z)$ does not depend on $t$; and $t\mapsto\Phi_X(Z_t)$ is a morphism $J\to J$: over a finite extension of $F$ the class $z$ is the image of a zero-cycle $w$ of degree zero of $S$, with Abel--Jacobi image $\operatorname{alb}(w)$; spreading $w$ out over a finite cover of $J$ gives $\Phi_X(Z_t)=\operatorname{alb}(w_\tau)$ for $\tau$ over a general $t$, and this is the specialization of the generic point. So it is a morphism agreeing with the identity at the generic point, hence is the identity. So $Z$ is a universal codimension-two cycle, against Corollary~\ref{cor-jac-universal}. Hence the map $A^2(X_F)\to\operatorname{Alb}_S(F)$ is not surjective. This is the failure of statement (B) of \cite[Th\'eor\`eme~4.6]{CTNotesJac} for this $F$. The theorem says that (B) is equivalent to each of (A) to (E). In (C) and (D) the maps of the second assertion are injective, since $\operatorname{Br}(X)=0$ \cite[Th\'eor\`eme~4.2]{CTNotesJac}, and the statements say that they are isomorphisms. The failure of (A), (C), (D) and (E) are the three assertions; the generic point itself is not in the image of $A_0(S_F)$, since it is not in the image of $A^2(X_F)$.
\end{proof}

Colliot-Th\'el\`ene notes \cite[Remarque~4.9]{CTNotesJac} that no smooth cubic threefold was known for which these statements fail. For function fields $F$ of one variable they hold for every smooth cubic threefold \cite[Corollaire~4.7]{CTNotesJac}; here $F$ has transcendence degree five over $\C$. They hold for every $F$ when $X$ is universally $\CH_0$-trivial, for example for the Fermat cubic \cite[Remarque~4.9]{CTNotesJac}. Rationally connected threefolds without a universal codimension-two cycle are due to Voisin; a surface with representable $\CH_0$ and without a universal zero-cycle is due to Alexandrou \cite{AlexandrouJac}.

\section{Polarizations, Prym varieties and the bounds}
This section transfers the known small curve multiples on principally polarized varieties to uniform integral factorizations.

\begin{lemma}[The polarization gcd]\label{lem-jac-delta}
For every abelian variety $A$, the gcd defining $\delta(A)$ is unchanged if only ample line bundles are used. If $n\in\JacIdeal(B)$ for every principally polarized $B$ of dimension $\dim A$, then $n\delta(A)\in\JacIdeal(A)$. In dimensions at most three, $\delta(A)\in\JacIdeal(A)$.
\end{lemma}
\begin{proof}
Fix a line bundle $L$ and an ample bundle $H$, and put $g=\dim A$. Riemann--Roch makes $p(t)=\chi(L\otimes H^t)$ a polynomial of degree at most $g$. The $(g+1)$st finite difference of $p(Tt)$ is zero, giving
\[
 \chi(L)=\sum_{j=1}^{g+1}(-1)^{j+1}\binom{g+1}{j}\chi(L\otimes H^{jT}).
\]
For sufficiently large $T$, all the bundles on the right are ample. Thus every Euler characteristic lies in the ideal generated by the ample ones, proving the gcd equality.

For ample $L$, Mumford's polarization descent gives a maximal isotropic finite subgroup scheme $H\subset K(L)$ and a quotient $f:A\to B=A/H$ with a principal polarization $M$ such that $f^*M\cong L$ \cite[\S23, Theorem~4 and Corollary~1, pp.~233--234]{MumfordJac}. Its degree is $d=\chi(L)$. The kernel is killed by $d$, so there is a homomorphism $f':B\to A$ with $f'f=[d]$. If $[n]_B=vu$ through Jacobians, then
\[
 [nd]_A=(f'v)(uf).
\]
Taking the gcd over ample $L$ proves the second assertion. Finally, every principally polarized variety of dimension at most three is a product of Jacobians by Oort--Ueno \cite[Theorem~4]{OortUenoJac}; use $n=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-jac-bounds}]
First work over $\C$. For a principally polarized $(B,\Xi)$ of dimension $h\le5$, Beauville's generalized Prym theorems give either a product of Jacobians or a homomorphism $j:B\to J$ to such a product with
\[
 j^*\Theta_J\equiv2\Xi
\]
\cite[Proposition~2.2, Theorems~5.4 and~6.5(i)]{BeauvillePrymJac}. Here the normalization in the generalized Prym construction matters. Beauville's Theorem~6.5(i), p.~178, realizes every such principally polarized variety as a generalized Prym satisfying his condition $(**)$. It is the connected norm kernel in the generalized Jacobian of the covering curve. The restriction of that curve's theta divisor is $2\Xi$, by Theorem~5.4, pp.~175--176. If $\nu:N\to\widetilde C$ is the normalization, Proposition~2.2, p.~155, identifies this theta divisor with the pullback of the product theta divisor on $J(N)$. Restricting $\nu^*$ to the Prym gives the required homomorphism $j$ and the displayed factor two. Put $q=\lambda_B^{-1}j^\vee\lambda_J:J\to B$. Then
\[
 qj=\lambda_B^{-1}\varphi_{j^*\Theta_J}=[2]_B.
\]
Push the Abel curves of the factors of $J$ forward by $q$. Their sum has associated homomorphism
\[
 q\lambda_J^{-1}q^\vee
   =\lambda_B^{-1}(j^\vee\lambda_Jj)\lambda_B^{-1}
   =2\lambda_B^{-1},
\]
so its curve class is $2\Xi^{h-1}/(h-1)!$. In the product-of-Jacobians case, twice the sum of the factor Abel curves gives the same statement. If $h=6$, Alexeev--Donagi--Farkas--Izadi--Ortega provide an effective curve of class $6\Xi^5/5!$ \cite[Corollary~2, p.~165]{ADFIOJac}; Lemma~\ref{lem-jac-matsusaka} gives the factorization.

The same characteristic-zero assertions hold over any algebraically closed field of characteristic zero. Define the polarized variety over a finitely generated subfield and embed that field into $\C$. The finitely many curve components and their data spread over a scheme of finite type over this subfield. After restricting to a suitable open subset, a closed point gives the same cycle-class equality over a finite field extension. Embedding that extension in the original algebraically closed field gives the desired cycle there. Equivalently the corresponding homomorphism identities descend in this way.

In characteristic $p>0$, the principally polarized variety lifts to a principally polarized abelian scheme over $W(k)$, because a principal polarization is separable \cite[Corollary~2.4.2 and proof, p.~287]{OortLiftJac}. On the geometric generic fibre the required curve exists by the characteristic-zero case. It is defined over a finite extension of the fraction field. After the resulting finite extension of discrete valuation rings, take its closure and specialize. Specialization preserves integral coefficients and the cycle class, by \cite[\S20.3, pp.~399--400, especially Example~20.3.5]{FultonJac} and smooth proper base change. This gives the required curve on $B$ in every prime-to-$p$ integral realization. Lemma~\ref{lem-jac-matsusaka} then gives $2\in\JacIdeal(B)$ or $6\in\JacIdeal(B)$.

Now let $A$ have dimension $g=2$ or $3$ and set $X=A\times\widehat A$. The homomorphism of its Poincar\'e bundle is the factor interchange $X\to\widehat X$, up to sign. Hence it is an isomorphism and
\[
 \chi(\mathcal P_A)^2=\deg\varphi_{\mathcal P_A}=1
\]
by abelian Riemann--Roch \cite[\S16]{MumfordJac}. In particular $\delta(X)=1$. The principally polarized bound in dimension $2g$ is $c=2$ for $g=2$ and $c=6$ for $g=3$. Lemma~\ref{lem-jac-delta} gives $c\delta(X)=c\in\JacIdeal(X)$. Compose with the inclusion and projection of $A$ to obtain $c\in\JacIdeal(A)$. The same lemma gives $\delta(A)\in\JacIdeal(A)$. Their gcd is in the ideal, proving the theorem.
\end{proof}

\begin{proposition}[Finite computation of the polarization index]
Choose line bundles representing a basis of $\NS(A)$ and write their first Chern classes as $D_1,\ldots,D_\rho$. The integer-valued polynomial
\[
 F(x_1,\ldots,x_\rho)=\frac{1}{g!}\deg\left(\sum_i x_iD_i\right)^g
\]
computes $\delta(A)$ as the gcd of its values on $\{0,1,\ldots,g\}^\rho$. For a surface this is
\[
 \delta(A)=\gcd\left(\frac{D_i^2}{2},\ D_iD_j\ (i<j)\right).
\]
In any dimension, if $\NS(A)=\Z[L]$ for an ample generator $L$, then $\delta(A)=\chi(L)$. A prime-to-$\ell$ isogeny $f:A\to B$ with $B$ principally polarized exists if and only if $\ell\nmid\delta(A)$.
\end{proposition}
\begin{proof}
Euler characteristic depends only on the N\'eron--Severi class and equals $F$ by Riemann--Roch. In each variable its degree is at most $g$. Newton interpolation expresses $F$ as an integral linear combination of products of binomial polynomials, whose coefficients are iterated finite differences at zero. Those coefficients are integral combinations of the displayed finite grid values. Conversely the coefficients generate all integral values because every binomial polynomial is integer-valued on $\Z$. Thus the ideal of all values is generated by this grid.

For a surface, expand the quadratic polynomial: its coefficients are $D_i^2/2$ and $D_iD_j$. These are recovered from its values at the basis vectors and their pairwise sums, so they generate the same ideal of values. In rank one the polynomial is $x^g\chi(L)$, whose values generate $\chi(L)\Z$.

If $\ell\nmid\delta(A)$, Lemma~\ref{lem-jac-delta} supplies an ample $L$ with $\ell\nmid\chi(L)$, and its principalization has degree $\chi(L)$ prime to $\ell$. Conversely the pullback of a principal polarization along a prime-to-$\ell$ isogeny has Euler characteristic equal to its degree. This makes $\ell\nmid\delta(A)$.
\end{proof}

\section{Minimal curve classes and very general varieties}
The integral Hodge theorem on a product of Jacobians gives the upper divisibility in the index comparison.

\begin{proof}[Proof of Theorem~\ref{thm-jac-minimal-index}]
Matsusaka's formula gives $M(A)\subset\JacIdeal(A)$, hence $\sJ(A)\mid m(A)$. Put $n=\sJ(A)$ and choose $A\xrightarrow{u}J\xrightarrow{v}A$ with $vu=[n]$. Regard $\gamma_A$ as a class in $H_2(A,\Z)$. Its pushforward $u_*\gamma_A$ is an integral Hodge class on $J$. Beckmann--de Gaay Fortman's theorem for products of Jacobians gives an integral cycle $z$ with
\[
 \cl(z)=u_*\gamma_A
\]
\cite[Theorem~1.2]{BdGFJac}. Its pushforward to $A$ has class
\[
 v_*\cl(z)=[n]_*\gamma_A=n^2\gamma_A,
\]
since $[n]$ acts by $n^2$ on $H_2(A,\Z)=\bigwedge^2H_1(A,\Z)$. Thus $m(A)\mid n^2$. The assertions about radicals and squarefree $m(A)$ follow prime by prime from these two divisibilities.

For very general principally polarized varieties, Engel--de Gaay Fortman--Schreieder prove $m(A)=2$ in dimensions four and five \cite[Corollary~1.2]{EGFSJac}. Since two is squarefree, the index comparison gives $\sJ(A)=m(A)=2$. Theorem~\ref{thm:all-odd-prime-obstruction} and \cite[Theorem~9.13]{EGFSJac} give $p\mid m(A)$ for every odd prime $p\le g/2$, as proved in Corollary~\ref{cor:all-odd-prime-indices}. The evenness theorem \cite[Theorem~1.1]{EGFSJac} supplies the prime two for $g\ge4$. Equality of radicals therefore gives the stated prime-product divisor of $\sJ(A)$. In dimension six, Theorem~\ref{thm-jac-bounds} gives $m(A)\mid6$, and the primes two and three give $6\mid m(A)$; squarefreeness yields $\sJ(A)=m(A)=6$. Finally $\theta^{g-1}=(g-1)!\gamma_A$ is an integral intersection cycle, proving the upper bound.
\end{proof}

\begin{remark}[The previously known evenness]
The evenness in very general dimension at least four also follows directly from \cite[Corollary~1.5]{EGFSJac}. Indeed if $vu=[n]$ with $n$ odd, then
\[
 A\times(\ker v)^0\longrightarrow J,\qquad (a,b)\longmapsto u(a)+b
\]
is an isogeny. Its kernel injects into $A[n]$, so it has odd order. The cited theorem excludes such an odd-degree isogeny. This proves the dimension-four and dimension-five conclusions together with $m(A)=2$, independently of the upper square divisibility. In dimension six, Theorem~\ref{thm:all-odd-prime-obstruction} at $p=3$ supplies the factor three; together these arguments give $\sJ(A)=m(A)=6$.
\end{remark}

\subsection{Failure of the specialization square in the earlier matroid-to-graph argument}\label{subsec-jac-odd-prime}
The equality $m(A)=6$ asserted for a very general sixfold in \cite[Theorem~1.2]{EGFSSixJac} uses its Theorem~2.13, which imports the older matroid-to-graph bridge. The all-prime lower bound in \cite[Theorem~1.1 and Corollary~1.2]{ESJac} uses its Theorem~1.8, explicitly importing \cite[Theorem~8.10]{EGFSOldJac}. The latter proof uses Theorems~4.10, 5.11 and~6.1 of that version. Its Proposition~4.19 makes splittings independent of the alteration stratum by a claimed commuting specialization/retraction square; Proposition~4.29 then uses that independence to prove that the sum of its colored edge chains is closed. The fourth version \cite[\S1.6, pp.~9--10]{EGFSJac} identifies the error in this square and replaces the descent argument by descent of formality.

Here is an explicit counterexample to the prescribed square in \cite[Proposition~3.20, Step~4, (3.4.9)]{EGFSOldJac}. Over $B=\mathbf A^3_{\C}$ with coordinates $u,v,t$ and boundary $D=(uvt=0)$, take the product over $B$ of the projective conic families
\[
 XY=u^2vZ^2,\qquad RS=tT^2.
\]
This is a flat projective family: every conic fibre has the same Hilbert polynomial, and products preserve flatness. Its node charts are $xy=u^2v$ and $rs=t$, while a smooth relative factor is written locally as $ab=1$. These are the required quasi-nodal normal forms, with one color for each conic. The six global coloring divisors are
\[
 (u,X),\ (u,Y),\ (v,X),\ (v,Y),\ (t,R),\ (t,S).
\]
Each is an irreducible effective Weil divisor; on the node charts these are the two branches over the corresponding boundary component, and on smooth charts each is empty or defined by the base coordinate. They satisfy both conditions of \cite[Definition~3.2]{EGFSOldJac}. The total space is a complete intersection with singular locus of codimension two (the first equation has singular locus $x=y=u=0$ and the second has nonzero $t$-derivative); hence it is normal.

Blow up the divisor $(u,X)$. The second conic is unchanged. Near the first node, the two Rees charts are
\[
 x=ub,\quad by=uv;\qquad
 u=xa,\quad y=xa^2v,
\]
with $a=b^{-1}$ on their overlap. At $q=(0,0,0)$ the first resolved fibre has components $L,M,R$ in a chain: $L$ is $b=0$, $M$ is $y=0$ in the first chart and $x=0$ in the second, and $R$ is $a=0$. They are the two strict transforms and the exceptional projective line. At $p=(\varepsilon,0,0)$, $\varepsilon\ne0$, the blowup is an isomorphism, since $u$ is a unit; the first dual graph is the edge $LR$. The closure of the $p$-branch $R$ has equation $xa=u$ along $v=0$, so its special fibre is $M\cup R$. Thus specialization sends $M$ to $R$ and contracts $MR$. The retraction prescribed in the cited Step~4 contracts the $u$-chart chamber adjacent to the blown-up divisor, namely $LM$, and sends $M$ to $L$.

Write $A_0,B_0$ for the components of the unchanged second nodal conic. The resolved one-skeleton at $q$ is the product of the path $L,M,R$ and the edge $A_0B_0$; at $p$ it is the square with vertices $LA_0,RA_0,LB_0,RB_0$. The two routes, $\alpha=\operatorname{sp}\circ\phi_q$ and $\beta=\phi_p\circ\operatorname{sp}'$, fix the second coordinate and send the first-coordinate vertex $M$ to $L$ and $R$, respectively. For the closed integral chain
\[
 c=[LA_0,MA_0]+[MA_0,MB_0]-[LB_0,MB_0]-[LA_0,LB_0],
\]
one obtains
\[
 \alpha_*c=0,\qquad
 \beta_*c=[LA_0,RA_0]+[RA_0,RB_0]-[LB_0,RB_0]-[LA_0,LB_0].
\]
The second chain generates the integral first homology of the square graph. Thus the prescribed square fails even on first homology. The inclusion of that graph into the full dual complex attaches its square two-cell and kills this generator, explaining exactly why compatibility in the full complex does not establish the needed one-skeleton statement.

This calculation refutes the prescribed commutation assertion of \cite[Proposition~3.20]{EGFSOldJac} (without excluding a different construction of graph splittings or contradicting the numerical lower bounds). In \cite[Theorem~1.8]{EGFSJac}, the geometric theorem instead produces formality of the characteristic lattice diagram, and the divisibility theorem uses the nonformality invariant $d_{\rm form}$ of \cite[Definition~9.9 and Theorems~9.10, 9.13]{EGFSJac}. Since \cite[Remarks~9.8 and~9.11]{EGFSJac} defers the proof of nonformality of $M(K_{2p+1})$ at odd primes $p$ to a later revision, the next subsection supplies a complete direct proof for every odd prime and applies \cite[Theorem~9.13]{EGFSJac} to establish the prime-product lower bound.

\subsection{The complete-graph obstruction at every odd prime}
\label{subsec:all-odd-prime-obstruction}

We prove the finite-diagram nonformality statement needed by
\cite[Theorem~9.13]{EGFSJac}. Throughout this subsection, a diagram is covariant.
For a finite poset $\mathcal P$, write
$\operatorname{Ext}_{\mathcal P,R}$ for Ext in the abelian category of
$R$-module diagrams on $\mathcal P$. All lattices used below are free of
finite rank at each object.

The following statement is the odd-prime part of Engel, de Gaay Fortman and Schreieder's assertion in \cite[Remarks~9.8 and~9.11, p.~58]{EGFSJac}. The contribution here is its complete proof, with the natural cochain comparison and the integral nonvanishing steps made explicit.

\begin{theorem}\label{thm:all-odd-prime-obstruction}
For every odd prime $p$, the characteristic integral cochain diagram of
the graphic matroid of $K_{2p+1}$ is not formal at $p$.
\end{theorem}

We give the cochain obstruction, its integral relative presentation, and
the proof of nonvanishing. The class itself is the
Koszul--Frobenius--Bockstein class $\kappa=\beta\psi\eta$ already defined
in \cite[Remark~7.6, p.~51]{EGFSJac}. The pure-power map and its
Postnikov interpretation also occur in
\cite[Lemma~2.5, Theorem~4.1, Corollary~4.3, and Proposition~9.4(2)]{PetrovSen}.
The positive Koszul extension is the one used in
\cite[Lemma~4.9, p.~11]{SolomadinTouzeFormality}; see also
\cite[\S6.2.1 and Proposition~6.6, p.~23]{BMTKoszul}.
These construction credits do not assert preservation of nonvanishing
under restriction. The necessary restriction maps and the finite-diagram
nonvanishing are proved below. The polynomial test functions are those
of \cite[Theorem~3.2, pp.~7--12]{ESJac}; we reproduce their coefficients
and prove the precise pairing with the present obstruction.

\subsubsection{A natural integral cochain obstruction}

Put $R=\Z_p$. For a free $R$-module $E$, use the invariant-tensor
realization
\[
 \Gamma^rE=(E^{\otimes r})^{\mathfrak S_r}.
\]
For a basis $(e_j)$, the element $\gamma_\alpha(e)$ is the sum of the
distinct tensor words having multiplicities $\alpha_j$, with
$\sum_j\alpha_j=r$. Thus the coproduct component
$\Gamma^rE\to\Gamma^{r-1}E\otimes E$ sends
$\gamma_\alpha$ to
$\sum_{\alpha_j>0}\gamma_{\alpha-\epsilon_j}\otimes e_j$.
Set
\[
 A_E^i=\Gamma^{p-i}E\otimes\Lambda^iE,\qquad
 d(a\otimes w)=\sum_j a_j\otimes(e_j\wedge w),
 \quad \Delta_{p-i-1,1}(a)=\sum_j a_j\otimes e_j.
\]
This gives the exact positive-weight Koszul sequence
\begin{equation}\label{eq:odd-positive-koszul}
 0\longrightarrow\Gamma^pE\longrightarrow A_E^1
 \longrightarrow\cdots\longrightarrow A_E^{p-1}
 \longrightarrow\Lambda^pE\longrightarrow0.
\end{equation}
Here is an integral contraction, also fixing all conventions used later.
Decompose by the total multiplicity vector of the symmetric and exterior
factors. In a nonzero such multidegree, let $j$ be the least index in its
support. On a basis vector $\gamma_\alpha\otimes e_J$, set $h=0$ when
$j\notin J$; when $j\in J$, remove $e_j$ from $e_J$ with its exterior
sign and increase $\alpha_j$ by one. The terms involving another index
cancel in $dh+hd$, and the $j$ term is the original vector. Thus
$dh+hd=1$ and $h^2=0$. No integer is divided in this calculation.
Let $\eta_E$ denote the $(p-1)$-extension
\eqref{eq:odd-positive-koszul}.

Define the natural map
\[
 \psi_E:\Gamma^pE\longrightarrow E/pE,
 \qquad \gamma_p(e_j)\longmapsto\bar e_j,
 \qquad \gamma_\alpha\longmapsto0
 \quad\text{if at least two }\alpha_j\text{ are positive}.
\]
For a matrix $f(e_i)=\sum_j a_{ji}e'_j$, the coefficient of the
pure target word $\gamma_p(e'_j)$ in $\Gamma^p(f)(\gamma_\alpha)$ is
\[
 \frac{p!}{\prod_i\alpha_i!}\prod_i a_{ji}^{\alpha_i}.
\]
Indeed every one of the $p!/\prod_i\alpha_i!$ distinct source words
contributes the displayed product to that pure target word. For
$\alpha=p\epsilon_i$ the coefficient is $a_{ji}^p$, which reduces
to $a_{ji}$ modulo $p$. For mixed $\alpha$, every $\alpha_i<p$,
so the multinomial coefficient is divisible by $p$. Thus
$\psi_{E'}\Gamma^p(f)=(f\bmod p)\psi_E$ on every basis vector,
including for maps between different ranks. Put
\begin{equation}\label{eq:odd-pullback}
 P_E=\{(e,a)\in E\oplus\Gamma^pE:\bar e=\psi_E(a)\}.
\end{equation}
The exact sequence
$0\to E\xrightarrow{e\mapsto(pe,0)}P_E\to\Gamma^pE\to0$
is the pullback of $0\to E\xrightarrow pE\to E/pE\to0$.
Splicing it with \eqref{eq:odd-positive-koszul} defines
\begin{equation}\label{eq:odd-kappa-definition}
 \kappa_E=\beta\psi_E\eta_E
 \in\operatorname{Ext}^{p}(\Lambda^pE,E).
\end{equation}
The same formulas define these extensions for any lattice diagram.
More explicitly, a functor from its indexing poset to finite free
modules, followed by evaluation of each term and each displayed map,
pulls the universal positive Koszul sequence back to
\eqref{eq:odd-positive-koszul}. Its map on the first term is the
distinct-word identification, its other maps are the usual tensor and
exterior maps, and it carries $\psi$, the pullback \eqref{eq:odd-pullback},
and the injection $(pe,0)$ to the identical formulas. These are the
actual restriction identifications with the cited universal construction.

\begin{lemma}\label{lem:odd-formality-kappa}
Let $L$ be a diagram of free integral lattices, and let
$E=L\otimes\Z_p$. Formality of its integral cochain diagram at $p$
implies $\kappa_E=0$.
\end{lemma}
\begin{proof}
We construct a map of complexes natural for every lattice homomorphism.
Here formality at $p$ means an isomorphism
\[
 C^\bullet_{\rm grp}(\operatorname{Hom}_{\Z}(L,\Z),\Z)
       \otimes\Z_p
 \simeq\bigoplus_q H^q[-q]
\]
in the derived category of $\Z_p$-module diagrams. These are precisely
\cite[Definitions~3.3 and~3.5, p.~24]{EGFSJac};
\cite[Definition~3.16, pp.~27--28]{EGFSJac} uses them for a regular
matroid's characteristic lattice diagram.
First, take the cosimplicial module $T(E)^n=E^n$, with outside cofaces
inserting zero, internal cofaces duplicating the relevant entry, and
codegeneracies deleting an entry. The normalized weight-$p$ divided
power complex is
\[
 G^n(E)=\bigoplus_{\substack{a_1+\cdots+a_n=p\\ a_j>0}}
       \Gamma^{a_1}E\otimes\cdots\otimes\Gamma^{a_n}E,
 \qquad 1\le n\le p.
\]
Its differential splits the $j$th factor by $\Delta_{b,c}$, $b,c>0$,
with sign $(-1)^j$. It is exact below degree $p$, and its last quotient
is the wedge map $E^{\otimes p}\to\Lambda^pE$. To verify this
integrally, let $V=E^*$ and $S=\operatorname{Sym}V$. The dual complex
is the weight-$p$ reduced bar complex of $S$, whose differential merges
the $j$th and $(j+1)$st factors with sign $(-1)^j$. The free bar
resolution of the augmentation module $R$ contracts by insertion of
the unit before normalization; the degenerate subcomplex contracts by
the same insertion and degeneracy identities. The free Koszul
resolution $S\otimes\Lambda^\bullet V$ resolves $R$: in each positive
multidegree the contraction moves one copy of the least supported
variable from the polynomial factor to the exterior factor when the
latter does not already contain it, with its exterior sign, and is
zero otherwise. The multiplication differential gives $dh+hd=1$.
Tensoring that resolution with $R$
gives $\Lambda^\bullet V$ with zero differential. In weight $p$ its
only homology is $\Lambda^pV$ in degree $p$. The comparison sends an
exterior basis vector to the alternating sum of its tensor words in
the bar complex. Evaluation on one fixed ordered word has coefficient
one, so its dual quotient is exactly the wedge map, with no factorial.
The terms and the homology are free over $R$, so dualizing preserves
these exact sequences and proves the assertion about $G$.

There is an actual map from the extension
$0\to\Gamma^pE\to G^2\to\cdots\to G^p\to\Lambda^pE\to0$
to \eqref{eq:odd-positive-koszul}. In degree $n$, keep only the
summand with composition $(p-n+1,1,\ldots,1)$, and send
\[
 a\otimes x_2\otimes\cdots\otimes x_n
 \longmapsto(-1)^{n-1}a\otimes(x_2\wedge\cdots\wedge x_n).
\]
All other summands map to zero. A split which makes the last part of
the first factor have degree one gives precisely the Koszul
differential. A split in a later factor of degree two dies after
wedge by symmetry. These are all potentially nonzero terms, and their
signs are $(-1)^{n+1}=(-1)^{n-1}$. The first endpoint is the identity;
the last is $(-1)^{p-1}=1$. Thus this extension represents $\eta_E$.

Replace its first term by $P_E$: define $D^1=P_E$, $D^n=G^n$ for
$2\le n\le p$, and use the projection to $\Gamma^pE$ followed by
the differential in degree one. Then $H^1(D)=E$, $H^p(D)=\Lambda^pE$,
and the connecting class is exactly \eqref{eq:odd-kappa-definition}.

For $\Lambda=\operatorname{Hom}_{\Z}(L,\Z)$, the integral group
cochains before normalization are
\[
 C^n(L)=\operatorname{Maps}(\Lambda^n,\Z)\otimes R.
\]
The Koszul resolution for the regular sequence $t_j-1$ in
$\Z[\Lambda]=\Z[t_1^{\pm1},\ldots,t_d^{\pm1}]$ computes their
cohomology: applying the trivial module kills its differentials and
gives $H^q=\Lambda^qE$, with $H^1$ identified by evaluation.
They embed in the $R$-valued functions. Indeed any putative relation
among finitely many integer functions is determined by their integer
value rows. Those rows generate a finitely generated subgroup of
$\Z^m$, so a finite integer matrix determines the kernel. Flatness of
$R$ over $\Z$ identifies its scalar-extended kernel, proving
injectivity. Modulo $p$, every function has an integer digit lift;
hence reduction is the full space of $\mathbb F_p$-valued functions.

For $u\in\Gamma^aE$, put $r_a(u)(g)=g^{\otimes a}(u)$. On a basis,
\[
 r_a(\gamma_\alpha)(g)=
 \frac{a!}{\prod_j\alpha_j!}\prod_j g(e_j)^{\alpha_j}.
\]
The evaluation $(e_1,\ldots,e_n)\mapsto\sum_jg_j(e_j)$ is
cosimplicial, so its weight-$p$ evaluation gives a map $r:G\to C$.
On the summand with positive parts $(a_1,\ldots,a_n)$ it is
\[
 r^n(u_1\otimes\cdots\otimes u_n)(g_1,\ldots,g_n)
 =\frac{p!}{a_1!\cdots a_n!}\prod_j r_{a_j}(u_j)(g_j).
\]
When $n\ge2$, each $a_j<p$, and the displayed integer coefficient is
divisible by $p$. Define
\begin{align*}
 f^1(e,a)(g)&=\frac{g(e)-r_p(a)(g)}p,\\
 f^n&=-r^n/p\qquad(2\le n\le p).
\end{align*}
The first numerator is zero modulo $p$ by \eqref{eq:odd-pullback}
and the definition of $\psi$. The preceding reduction statement
puts it in $pC^1(L)$, so division takes place in the stated integral
cochains and is unique. The cosimplicial identity for $r$, together
with the fact that $g\mapsto g(e)$ is a one-cocycle, proves $df=fd$.
The formulas vanish on degenerate group-cochain arguments, so they
also give a map to normalized cochains. On the injection
$e\mapsto(pe,0)$, $f^1$ is $g\mapsto g(e)$ and therefore induces the
identity on $H^1=E$. At the last degree it is
$-(p-1)!\prod_jg_j(x_j)$. For a lattice map $u$, the identity
$g'(u(e))=(u^*g')(e)$ proves naturality of every formula, including
the uniquely divisible numerators.

Formality gives a morphism in the derived category of diagrams
$\rho:C\to E[-1]$ which induces the identity on $H^1$: take the
degree-one projection from a formality isomorphism and correct its
induced automorphism of $E$. Hence $\rho f$ retracts
$E[-1]\to D$, since
$\operatorname{Hom}(E[-1],E[-1])=\operatorname{Hom}(E,E)$ in that
derived category. The triangle with other endpoint
$\Lambda^pE[-p]$ splits. Its connecting class, already identified by
the displayed extension map, is $\kappa_E$, which is therefore zero.
\end{proof}

\subsubsection{The tensor-root Ext bound}

Let $\Pi_n$ be the full partition poset of $\{0,\ldots,n-1\}$,
ordered by refinement. Its root diagram is
\[
 L_P=\{(x_v)\in R^n:\sum_{v\in B}x_v=0
                 \text{ for every block }B\text{ of }P\}.
\]
For $P\in\Pi_n$, let $Q_P$ be the diagram equal to $R$ at every
$P'\ge P$, zero elsewhere, with identity maps on its support.
It is projective because $\operatorname{Hom}(Q_P,X)=X_P$.

\begin{lemma}\label{lem:odd-tensor-root-ext}
Let $R$ be $\Z$, $\Z_p$, or $\mathbb F_p$. For $a\ge1$,
\[
 \operatorname{Ext}^q_{\Pi_n,R}(L^{\otimes a},L)=0
 \qquad\text{whenever }0<q<n-a-1.
\]
The same statement holds after omitting the discrete partition.
\end{lemma}
\begin{proof}
The assertion is vacuous for $n=1$, so assume $n\ge2$.
We first give the projective resolution and then compute the needed
range of its Hom complex. For a vertex set $A$ of size at least two,
let $P_A$ have $A$ as its only nonsingleton block, and let
$\operatorname{or}(A)$ be its oriented rank-one module. Set
\[
 R_q(L)=\bigoplus_{|A|=q+2}Q_{P_A}\otimes\operatorname{or}(A),
 \qquad q\ge0.
\]
The differential deletes the $j$th vertex with sign $(-1)^j$, using
indices starting at zero; the augmentation sends $[u,v]$ to
$e_v-e_u$. At a partition $P$, this is the direct sum over its
blocks of the positive simplex chains resolving the augmentation
module of that block. Coning to the least vertex proves exactness
integrally. Moreover $Q_P\otimes Q_{P'}=Q_{P\vee P'}$.
Thus the total tensor product of $a$ copies is a projective
resolution of $L^{\otimes a}$; objectwise exactness follows by
tensoring the displayed split contractions. Its Hom complex has,
in degree $q$, one copy of
$L_{P_{A_1}\vee\cdots\vee P_{A_a}}$ for every tuple
\begin{equation}\label{eq:odd-root-tuples}
 |A_j|\ge2,\qquad q=\sum_j(|A_j|-2).
\end{equation}
Adding a vertex $v$ to row $j$ has sign
\begin{equation}\label{eq:odd-root-sign}
 (-1)^{\sum_{l<j}(|A_l|-2)+\operatorname{pos}(v,A_j\cup\{v\})},
\end{equation}
where $\operatorname{pos}$ starts at zero, and coefficient map the
inclusion of root lattices.

For an ordered edge set $E$ and a covariant coefficient diagram $V$,
write its full Boolean cochain cube as
\[
 C_E^k(V)=\bigoplus_{|I|=k}V_I,
\]
with the addition of $e\notin I$ carrying sign
$(-1)^{|\{f\in I:f<e\}|}$. The scalar cube is the exterior algebra
on $R^E$ with differential left multiplication by $\sum_{e\in E}e$;
contraction with any one coordinate is a contracting homotopy when
$E\ne\varnothing$.

We claim that for a graph of rank $r$, allowing loops and multiple
edges, its span cube $C_E(L)$ has cohomology only in degree $r$.
For the simple connected bipartite graphs $K_{a,n}$ of rank at least
two used below, this concentration over a field is a dual quotient
form of the Boolean natural-sheaf calculation of Everitt--Turner
\cite[arXiv version~2, \S3.1 and Theorem~8]{EverittTurnerBooleanJac}.
The precise coefficient comparison is as follows. Use their essential
arrangement in the dual of the full root space, and put
$H_I=\operatorname{ann}(L_I)\subset M^*$. Evaluation identifies
$L_I^*=M^*/H_I$, naturally under deletion. Therefore the dual of our
addition cube is their deletion chain complex with coefficients
$M^*/H$; the sign for deleting the $j$th edge is $(-1)^{j-1}$ in
their one-based ordering, exactly the dual of our sign. The exact sequence
$0\to H\to\underline{M^*}\to M^*/H\to0$, together with the
contractible constant cube, shifts their degree $r-1$ natural-sheaf
homology to our degree $r$ span cohomology. For the integral
graphical case used here we give the full deletion--contraction
proof.

Choose the last edge $e$ and set $E'=E\setminus\{e\}$,
$V_I=L_I$, $W_I=L_{I\cup\{e\}}$. The cube is the shifted cone
of the inclusion $f:C_{E'}(V)\to C_{E'}(W)$. Explicitly its
differential on degree $k$ pairs is
\[
 (v,w)\longmapsto(d_Vv,\ d_Ww+(-1)^kf(v)),
 \quad(v,w)\in C_{E'}^k(V)\oplus C_{E'}^{k-1}(W).
\]
The change $(v,w)\mapsto(v,(-1)^kw)$ gives the usual cone shifted
by $-1$. A loop gives $f=1$, hence a contractible cone. For a
nonloop there is a natural exact sequence
\[
 0\longrightarrow\underline{Ry_e}\longrightarrow W
 \longrightarrow L^{G/e}\longrightarrow0.
\]
The last map identifies the endpoints of $e$, or equivalently
passes from the root lattice to its quotient by $Ry_e$. If
$E'\ne\varnothing$, the constant kernel has contractible cube.
If $e$ is a coloop, deleting it leaves no path between its endpoints,
so $L_I\cap Ry_e=0$ for all $I\subset E'$. Hence
$L_I\to L_{I\cup e}/Ry_e$ is an isomorphism, and the cone again
has zero cohomology. In the remaining case deletion has rank $r$
and contraction rank $r-1$. Induction and the cone long exact
sequence put its cohomology only in degree $r$. The empty graph
and the one-edge loop or nonloop verify the induction bases.
This proves the claim over each stated ring.

For the coordinate edge diagram $F=\bigoplus_{e\in E}Q_e$,
the cube of $Q_e$ is the scalar cube on $E\setminus\{e\}$ shifted
by one. Thus $C_E(F)$ is contractible for $|E|\ge2$.
The exact sequence $0\to K\to F\to L\to0$ now gives
\begin{equation}\label{eq:odd-cycle-full-cube}
 H^k C_E(K)=H^{k-1} C_E(L),
\end{equation}
so its cohomology is concentrated in degree $r+1$.
The same assertion follows directly in the zero- and one-edge cases.

Apply this to the bipartite graph $K_{a,n}$. Its $a$ row vertices
are ordered first by row, and its edges in row $j$ are specified by
a subset $A_j$ of the $n$ ordinary vertices. For a set $J$ of rows,
let $C_{a,J}(K)$ be the subcomplex imposing $|A_j|\ge2$ for
$j\in J$, with no condition on the other rows. We prove
\begin{equation}\label{eq:odd-truncated-cycle}
 H^k C_{a,J}(K)=0\qquad(k<n+a)
\end{equation}
by induction on $a$ and then on $|J|$. For $a=0,1$, the cycle
modules are zero. For $J=\varnothing$, the rank of $K_{a,n}$ is
$n+a-1$, so \eqref{eq:odd-cycle-full-cube} proves the assertion.
To impose the condition on one more row, quotient the old complex
by the new subcomplex. In this quotient that row has zero or one
edge. It is isolated or a leaf; every cycle coefficient on its
edge is zero. Deleting the row therefore identifies the cycle
module with the cycle module of the remaining rows, and its inverse
extends coefficients by zero. Under these actual maps the quotient
complex is
\[
 C_{a-1,J}(K)\otimes E_n,\qquad
 E_n=[R\xrightarrow{1\mapsto(1,\ldots,1)}R^n]
 \quad\text{in degrees }0,1.
\]
Moving the selected row to the last position multiplies an oriented
edge subset by its permutation sign, giving the usual tensor signs.
The vector $(1,\ldots,1)$ together with all but one coordinate
vectors is an integral basis of $R^n$; consequently $E_n$ is the
direct sum of a contractible complex and $R^{n-1}$ in degree one.
The outer induction gives zero cohomology of this quotient below
$n+a$. The long exact sequence and the inner induction prove
\eqref{eq:odd-truncated-cycle} for every set $J$.

For a tuple $A=(A_1,\ldots,A_a)$ with all $|A_j|\ge2$, put
$U_A=\bigoplus_j\operatorname{Aug}(R^{A_j})$. Summing their
coordinate vectors gives a natural exact sequence
\begin{equation}\label{eq:odd-bipartite-exact}
 0\longrightarrow K(K_{a,n}|_A)\longrightarrow U_A
 \longrightarrow L_{P_{A_1}\vee\cdots\vee P_{A_a}}
 \longrightarrow0.
\end{equation}
The image is the stated root lattice because paths in the union
of the cliques on $A_j$ generate its roots. The kernel consists of
coefficients $x_{jv}$ whose sum is zero at each row and each ordinary
vertex. These are exactly the bipartite cycle equations; sending a
cycle to the vectors $(x_{jv})_v$ is the displayed injection and its
inverse reads those edge coefficients. Thus exactness is natural
under every row enlargement.

For completeness, compute the middle cube. Let $D_n$ be the scalar
subset cube truncated to subsets of size at least two. The quotient
of the full contractible scalar cube by $D_n$ is $E_n$, so
$D_n$ has only $H^2=R^{n-1}$. These classes are represented by
the differentials of singletons, modulo the sum of all singletons.
Let $V_n$ be the same truncated cube with coefficients $R^A$.
It splits by a marked vertex. The full marked-vertex cube is a
contractible scalar cube on the other vertices; truncation removes
only its degree-one singleton. Hence $V_n$ has only $H^2=R^n$.
The exact sequence of cubes
\[
 0\longrightarrow U_n\longrightarrow V_n\longrightarrow D_n
 \longrightarrow0,
 \qquad(U_n)_A=\operatorname{Aug}(R^A),
\]
induces on $H^2$ the quotient $R^n\to R^n/R(1,\ldots,1)$.
Thus $U_n$ has only $H^2=R$, represented on a pair $u<v$ by
$e_v-e_u$; the triangle differential of this representative is zero.
All these representatives and the scalar contractions are integral,
so these are split complexes up to free contractible summands.

The cube of $U_A$ is
\[
 \bigoplus_{j=1}^a
 D_n^{\otimes(j-1)}\otimes U_n\otimes D_n^{\otimes(a-j)}.
\]
It therefore has cohomology only in edge-count degree $2a$.
The right cube in \eqref{eq:odd-bipartite-exact}, shifted down by
$2a$, is precisely the Hom complex \eqref{eq:odd-root-tuples}.
Its row sign is \eqref{eq:odd-root-sign}: replacing $|A_l|$ by
$|A_l|-2$ changes the exponent by the even number $2(j-1)$.
For $q>0$ its cohomology is consequently the cycle-cube cohomology
in degree $q+2a+1$. Equation~\eqref{eq:odd-truncated-cycle} makes
this zero whenever $q+2a+1<n+a$, or $q<n-a-1$.

The nondiscrete partitions form an upper set. Extension by zero
along its inclusion is exact and left adjoint to restriction.
Every term of the root resolution and $L^{\otimes a}$ is zero
at the discrete partition. The adjunction therefore identifies
the two Ext groups in the assertion. This completes the proof.
\end{proof}

\subsubsection{The relative presentation of the same class}

Let $S$ be the oriented edge set of a complete graph on $n$ vertices.
Write $\mathcal B=2^S$ for the Boolean inclusion poset and
$M=\operatorname{Aug}(R^n)$. For $s=(u,v)$, $u<v$, put
$y_s=e_v-e_u$. Define diagrams
\[
 F_I=R^I,\qquad L_I=\langle y_s:s\in I\rangle\subset M,
 \qquad K_I=\ker(F_I\xrightarrow{q}L_I),
 \quad q(e_s)=y_s.
\]
The lattice $L_I$ consists of vectors whose coordinate sum is zero
on each connected component of $I$. A spanning tree in each component
proves this equality and its saturation. Thus $K,F,L$ are pointwise
free and $0\to K\to F\xrightarrow qL\to0$ is exact integrally.

Set $T_i=\Gamma^{p-i}K\otimes\Lambda^iF$. Its differential
$d_{\rm rel}:T_i\to T_{i+1}$ is the coproduct in $K$ followed by
its inclusion into the exterior factor $F$, with the same left-wedge
convention as above. There is an exact sequence
\begin{equation}\label{eq:odd-relative-koszul}
 0\longrightarrow\Gamma^pK\longrightarrow T_1\longrightarrow
 \cdots\longrightarrow T_p=\Lambda^pF
 \xrightarrow{\Lambda^pq}\Lambda^pL\longrightarrow0.
\end{equation}
Indeed an objectwise splitting $F=K\oplus L$ decomposes it by the
number $r$ of exterior $L$ factors. The summand is the positive
Koszul complex of $K$ in weight $p-r$, tensored with $\Lambda^rL$;
the only surviving summand has $r=p$ and is the last endpoint.
This proves exactness without choosing a natural splitting. Denote
the $p$-extension \eqref{eq:odd-relative-koszul} by $\zeta$.

Use the fixed edge order in every coordinate submodule $F_I$. The
least-supported-index contraction $h_F$ of $A_F$ commutes with every
coordinate inclusion, because the support and its least edge do not
change. Let $D_F:\Gamma^pF\to F$ extract pure powers in this ordered
basis: $D_F(\gamma_p(e_s))=e_s$ and $D_F$ is zero on mixed basis
vectors. Its reduction is $\psi_F$. Naturality of $\psi$ and $qK=0$
give $qD_F(\Gamma^pK)\subset pL$. Consequently
\begin{equation}\label{eq:odd-gamma}
 \gamma_K=\frac{qD_F|_{\Gamma^pK}}p:\Gamma^pK\longrightarrow L
\end{equation}
is an integral natural morphism.

\begin{lemma}
For odd $p$, with the displayed conventions, one has
$\kappa_L=\gamma_K\zeta$ in
$\operatorname{Ext}_{\mathcal B,R}^{p}(\Lambda^pL,L)$.
\end{lemma}
\begin{proof}
Let $j_i:T_i\to A_F^i$ be induced by $K\to F$, and put
$H_i=A_qh_Fj_i:T_i\to A_L^{i-1}$.
The contraction identity gives
\[
 dH_i+H_{i+1}d_{\rm rel}=0\quad(i<p),
 \qquad dH_p=\Lambda^pq,
\]
since $A_qj_i=0$ when the divided-power degree is positive.
Map \eqref{eq:odd-relative-koszul} to the spliced extension defining
$\kappa_L$ by the left endpoint $\gamma_K$, the right endpoint
$\id_{\Lambda^pL}$, and
\begin{align*}
 f_1(t)&=\bigl(qD_Fh_Fj_1(t),\ H_1(t)\bigr)\in P_L,\\
 f_i(t)&=(-1)^{p-i}H_i(t)\qquad(2\le i\le p).
\end{align*}
The first pair lies in $P_L$, since modulo $p$ its first coordinate
is $q\psi_F(h_Fj_1t)=\psi_L(H_1t)$. On $a\in\Gamma^pK$, the
left square is
\[
 f_1d_{\rm rel}(a)=(qD_Fa,\ A_qa)=(p\gamma_K(a),0),
\]
using $h_Fd=1$ in exterior degree zero. The first middle square uses
$dH_1=-H_2d_{\rm rel}$ and $(-1)^{p-2}=-1$; every remaining square
uses the same displayed contraction identity and consecutive signs.
The last square is $dH_p=\Lambda^pq$. Thus this is a morphism of
the complete integral extensions, with the claimed endpoint maps.
It proves the stated equality of their Yoneda classes.
\end{proof}

\subsubsection{Closure, upper intervals, and mixed Ext groups}

We specify the change of indexing category before using the root bound.
Let $c:\mathcal B\to\Pi_n$ send an edge set to its component
partition, and let $i:\Pi_n\to\mathcal B$ send a partition to
the union of the complete graphs on its blocks. Then
\[
 c(I)\le P\ \Longleftrightarrow\ I\subset i(P),
 \qquad ci=\id.
\]
For a diagram $X$ on $\mathcal B$, its left Kan extension satisfies
\[
 (\operatorname{Lan}_cX)_P
 =\mathop{\operatorname{colim}}_{c(I)\le P}X_I=X_{i(P)},
\]
since $i(P)$ is terminal in that comma category. Thus
$\operatorname{Lan}_c=i^*$ is exact, with unit
$X_I\to X_{i(c(I))}$ and identity counit. The right adjoint $c^*$
preserves injectives. Applying this adjunction to an injective
resolution gives the actual natural isomorphism
\begin{equation}\label{eq:odd-closure-ext}
 \operatorname{Ext}^q_{\mathcal B,R}(X,c^*Y)
 =\operatorname{Ext}^q_{\Pi_n,R}(i^*X,Y).
\end{equation}
The spanning-tree root description identifies $L_{\mathcal B}=c^*L$.
The restriction $i^*F$ has every edge within every block, and
$i^*K=\ker(i^*F\to L)$. These are the completed flat diagrams used
on the right of \eqref{eq:odd-closure-ext}. No identification of
$F_I$ with $F_{i(c(I))}$ is made: the unit is their actual coordinate
inclusion. In particular subsequent lifts into $F$ will be taken
in the Boolean category.

Hereafter use $F,K$ on $\Pi_n$ for these completed diagrams.
For $P_0\in\Pi_n$, the upper interval $\mathcal U=\{P\ge P_0\}$
has exact extension by zero $j_!$ left adjoint to restriction $j^*$.
Since $Q_{P_0}\otimes X=j_!j^*X$, one obtains
\begin{equation}\label{eq:odd-filter-ext}
 \operatorname{Ext}^q_{\Pi_n,R}(Q_{P_0}\otimes X,Y)
 =\operatorname{Ext}^q_{\mathcal U,R}(j^*X,j^*Y).
\end{equation}
Write the blocks of $P_0$ as $B_1,\ldots,B_m$, choose
$b_a\in B_a$, and put $r=\operatorname{rank}P_0=n-m$.
The interval is $\Pi_m$. Let $L_0=L_{P_0}$ and let $L_m$ be the
root diagram on its block indices. Block sums define
$q_0:L|_{\mathcal U}\to L_m$, and
$\sigma(e_b-e_a)=e_{b_b}-e_{b_a}$ defines a section. Thus
\begin{equation}\label{eq:odd-filter-L}
 L|_{\mathcal U}=\underline{L_0}\oplus L_m,
 \quad (l,z)\mapsto l+\sigma z,
 \quad x\mapsto(x-\sigma q_0x,q_0x).
\end{equation}

We also need the kernel, with its maps. Orient an edge in either
direction by changing its sign as necessary. Let $F_0$ be the
constant module of internal edges in the blocks $B_a$, and
$K_0=\ker(F_0\to L_0)$. Write
$\ell_u=e_u-e_{b_a}$ for $u\in B_a$, and choose the internal-star
section $j_0:L_0\to F_0$ which sends $\ell_u$ to the edge
$b_a\to u$. For $a<b$ take the canonical cross edge
$z_{ab}=b_a\to b_b$. For each other cross edge $u\to v$,
$u\in B_a$, $v\in B_b$, the vector
\[
 g_{uv}=(u\to v)-j_0(\ell_v-\ell_u)-z_{ab}
\]
is a cycle and exists exactly on the filter where blocks $a,b$
are merged. Consequently
\begin{equation}\label{eq:odd-filter-K}
 K|_{\mathcal U}
 =\underline{K_0}\oplus
 \bigoplus_{a<b}Q_{ab}^{\,|B_a||B_b|-1}\oplus K_m.
\end{equation}
The map on the middle summand sends its generators to the displayed
$g_{uv}$, and the map on $K_m$ uses the canonical cross edges.
To invert it, read the coefficients of the noncanonical cross
edges and subtract those multiples of $g_{uv}$. What remains is
supported on canonical cross edges and internal edges. Its block
sums make the canonical coefficients an element of $K_m$; the
remaining internal coefficient lies in $K_0$ after using the
section $j_0$. This triangular procedure is integral and commutes
with each further merging of blocks, proving the natural splitting.

Expansion of $K^{\otimes a}\otimes L^{\otimes b}$ under
\eqref{eq:odd-filter-L}--\eqref{eq:odd-filter-K} is a finite direct
sum, with free constant multiplicities, of terms
\begin{equation}\label{eq:odd-filter-terms}
 Q_H\otimes K_m^{\otimes a'}\otimes L_m^{\otimes b'},
 \quad a'\le a,\quad b'\le b,\quad
 \operatorname{rank}H\le a-a'.
\end{equation}
The rank inequality holds because each factor from the cross-edge
summands contributes one atom, and each factor lost to a constant
summand contributes none. If $a'=a$, no cross-edge or constant $K$
factor was chosen, so $H$ is the discrete partition.

For any pointwise free diagram $X$ and a free constant target $V$,
positive Ext to that target vanishes. Indeed a poset with terminal
object $T$ has
$\operatorname{Hom}(X,\underline V)=\operatorname{Hom}_R(X_T,V)$.
The constant functor is right adjoint to the exact evaluation at $T$,
so it sends injective modules to injective diagrams. Applying it to
an injective resolution gives
$\operatorname{Ext}^q(X,\underline V)=\operatorname{Ext}^q_R(X_T,V)=0$
for $q>0$. This argument also applies over $\Z_p$, where a free
constant target need not be an injective object.

\begin{lemma}\label{lem:odd-mixed-ext}
For $a,b\ge0$, over any of the rings in
Lemma~\ref{lem:odd-tensor-root-ext},
\[
 \operatorname{Ext}^q_{\Pi_n,R}
 (Q_{P_0}\otimes K^{\otimes a}\otimes L^{\otimes b},L)=0
 \quad\text{if }0<q<n-\operatorname{rank}P_0-2a-b-1.
\]
On the Boolean edge poset the same bound holds with $Q_J$ in
place of $Q_{P_0}$ and $\operatorname{rank}c(J)$ in the bound.
\end{lemma}
\begin{proof}
We prove all filtered assertions simultaneously by induction on $a$,
for every $n$ and $b$. For $a=0$, the unfiltered case is
Lemma~\ref{lem:odd-tensor-root-ext} if $b>0$. If $b=0$, its source
is the constant module, representable at the discrete partition,
and hence projective. For a general filter use
\eqref{eq:odd-filter-ext} and \eqref{eq:odd-filter-L}: source terms
are constant free multiplicities of $L_m^{\otimes b'}$, $b'\le b$,
and the target is $L_m$ plus a constant. The preceding constant-target
vanishing and the unfiltered bound prove the claim.

Suppose all filtered cases with $K$ exponent less than $a$ have
been proved. First prove the unfiltered case with exponent $a$.
Tensoring the pointwise split exact presentation by the other free
factors gives
\[
 0\to K^{\otimes a}L^{\otimes b}
 \to F\otimes K^{\otimes(a-1)}L^{\otimes b}
 \to K^{\otimes(a-1)}L^{\otimes(b+1)}\to0.
\]
Here and below juxtaposition denotes tensor product. Write
$T=n-2a-b-1$. The middle term is a sum of atom-filtered terms
with prior $K$ exponent; their vanishing threshold is
$n-1-2(a-1)-b-1=T+1$. The right term has threshold
$n-2(a-1)-(b+1)-1=T+1$ as well. If $0<q<T$, the
contravariant Ext sequence has zero middle-term Ext in degree $q$
and zero right-term Ext in degree $q+1$, because $q+1<T+1$.
It therefore gives the desired vanishing in degree $q$.

Now take an arbitrary filter and put $m=n-\operatorname{rank}P_0$.
Use the expansion \eqref{eq:odd-filter-terms}. Constant targets again
give no positive Ext. A term with $a'=a$ is unfiltered on $\Pi_m$
and is covered by the case just proved; $b'\le b$ only increases
its threshold. A term with $a'<a$ is covered by the induction
hypothesis, and its threshold satisfies
\[
 m-\operatorname{rank}H-2a'-b'-1
 \ge m-2a-b-1.
\]
This proves every filtered case at exponent $a$. If $m=1$, the
interval has one object and the source is free, which gives the
same assertion directly. Finally \eqref{eq:odd-closure-ext} sends
$Q_J$ to $Q_{c(J)}$ and the Boolean presentation to the completed
flat presentation. It therefore proves the Boolean assertion.
\end{proof}

All these inductions take place on the full partition poset, where
the constant source is projective. For applications on nonempty
edge sets or nondiscrete partitions, extension by zero along the
corresponding upper-set inclusion gives the exact Ext comparison
whenever the source vanishes at the omitted initial object. Every
actual source used below has a positive $F$, $K$, or $L$ factor
and satisfies this condition. No formality assertion at an extra
initial object is needed.

\subsubsection{The integral Hom lift and the higher connecting maps}

Return to $R=\Z_p$, with $p$ an odd prime, and set $n=2p+1$.
All maps in the next lemma are on the Boolean edge poset.

\begin{lemma}\label{lem:odd-first-hom-lift}
Every natural morphism $\phi:T_1=\Gamma^{p-1}K\otimes F\to L$
lifts through $q:F\to L$: there is a natural integral
$\nu:T_1\to F$ with $q\nu=\phi$.
Moreover,
\[
 \operatorname{Ext}^{i-1}_{\mathcal B,R}(T_i,L)=0
 \qquad(2\le i\le p).
\]
\end{lemma}
\begin{proof}
Put $a=p-1$, so $n=2a+3$. Since $a!$ is a unit in $R$,
the averaging idempotent $(a!)^{-1}\sum_{\sigma\in\mathfrak S_a}\sigma$
makes $\Gamma^aK$ a natural direct summand of $K^{\otimes a}$.
Decompose $F=\bigoplus_sQ_s$. For one component
$\phi_s:Q_s\Gamma^aK\to L$, compose with averaging to obtain a
map on $X_0=Q_sK^{\otimes a}$. Extend it successively to
\[
 X_k=Q_sF^{\otimes k}K^{\otimes(a-k)},\quad0\le k\le a.
\]
There is a pointwise split exact sequence
\[
 0\to X_k\to X_{k+1}\to
 Y_k=Q_sF^{\otimes k}LK^{\otimes(a-k-1)}\to0.
\]
Expansion in the $F$ basis gives terms $Q_JLK^{\otimes(a-k-1)}$
with $\operatorname{rank}c(J)\le k+1$. Their threshold in
Lemma~\ref{lem:odd-mixed-ext} is at least
\[
 n-(k+1)-2(a-k-1)-1-1=k+2>1.
\]
Thus $\operatorname{Ext}^1(Y_k,L)=0$, and restriction
$\operatorname{Hom}(X_{k+1},L)\to\operatorname{Hom}(X_k,L)$
is surjective. At the end $X_a=Q_sF^{\otimes a}$ is a direct
sum of Boolean representables $Q_J$, and hence projective.
Its extended map to $L$ lifts through the epimorphism $F\to L$.
Restrict this lift back to $Q_s\Gamma^aK$ and sum over $s$.
These are actual extensions and projective lifts in the Boolean
category, so their target is $F_I=R^I$ at each $I$; the use of
\eqref{eq:odd-closure-ext} only calculated the Ext vanishings.

For $2\le i<p$, put $a=p-i$. Again $a!$ is a unit, so $T_i$
is a direct summand of $K^{\otimes a}\otimes\Lambda^iF$.
The exterior edge basis decomposes $\Lambda^iF$ as
$\bigoplus_{|J|=i}Q_J$. Its threshold is
\[
 n-\operatorname{rank}c(J)-2(p-i)-1
 =2i-\operatorname{rank}c(J)\ge i.
\]
The positive degree $i-1$ is strictly below this threshold.
For $i=p$, $T_p=\Lambda^pF$ is itself projective. This proves
all the stated vanishings.
\end{proof}

Let $Z_0=\Gamma^pK$, let $Z_i$ be the successive images in
\eqref{eq:odd-relative-koszul}, and put $Z_p=\Lambda^pL$.
Then $0\to Z_{i-1}\to T_i\to Z_i\to0$ is exact for
$1\le i\le p$. The first connecting map
\[
 \operatorname{Hom}(Z_0,L)\longrightarrow
 \operatorname{Ext}^1(Z_1,L)
\]
has kernel the restrictions of $\operatorname{Hom}(T_1,L)$.
For $i\ge2$, the kernel of the next connecting map
$\operatorname{Ext}^{i-1}(Z_{i-1},L)\to\operatorname{Ext}^i(Z_i,L)$
is an image of $\operatorname{Ext}^{i-1}(T_i,L)$, hence is zero
by Lemma~\ref{lem:odd-first-hom-lift}. Their composite sends
$\gamma_K$ to $\gamma_K\zeta=\kappa_L$.
Consequently, a vanishing $\kappa_L=0$ would give an actual
integral equality of natural maps
\begin{equation}\label{eq:odd-integral-boundary}
 \gamma_K=\phi d_{\rm rel}=q\nu d_{\rm rel}
 \quad\text{on }\Gamma^pK,
 \qquad \nu:T_1\to F.
\end{equation}
The next calculation excludes this equality by reducing these maps
modulo $p$.

\subsubsection{The polynomial functional on the entire first boundary}

Write $k=\mathbb F_p$ and reduce the actual lattice presentation
modulo $p$. At the terminal edge set put
\[
 W=k^S/\operatorname{im}(M^*\to k^S)=K_S^*.
\]
Let $w_{uv}$ be the image of the edge coordinate for $u<v$,
and extend by $w_{vu}=-w_{uv}$. The edges with
$1\le u<v\le2p$ form a basis of $W$, because the edges from
vertex zero form a basis of $M$ and eliminate the coboundary
coordinates. The vertex relation is
\[
 w_{0i}=\sum_{\substack{j=1\\ j\ne i}}^{2p}w_{ij}.
\]
Let $x_{ij}\in W^*=K_S$ be their dual variables, with
$x_{ji}=-x_{ij}$. Put $z_i=x_{i,2p}$ for $1\le i<2p$ and
$H=\{1,\ldots,2p-1\}$.

We now print the test tuple, including its choices. For each
$J\subset H$ of size $p-1$, put $C=H\setminus J$ and choose
$q_J=\max C$. Define a skew matrix on $C$ by
\[
 a_{i q_J}^J=1\ (i\ne q_J),\qquad
 a_{q_J i}^J=-1\ (i\ne q_J),\qquad
 a_{ij}^J=0\text{ otherwise}.
\]
Every row sum is one in $k$: the last row has sum
$-(p-1)=1$. Set, for distinct $i,j\in H$,
\[
 c_{ij}=\sum_{\substack{J\subset H\setminus\{i,j\}\\ |J|=p-1}}
             a_{ij}^J\prod_{r\in J}z_r,
 \qquad c_{ji}=-c_{ij}.
\]
These polynomials are independent of $z_i,z_j$, and their row sums
are
\begin{equation}\label{eq:odd-test-row-sum}
 \sum_{j\in H\setminus\{i\}}c_{ij}
   =\sigma_{p-1}(z_1,\ldots,\widehat z_i,\ldots,z_{2p-1}).
\end{equation}
Indeed the coefficient of each squarefree monomial indexed by $J$
is the row sum of the matrix on its complementary set $C$.
Define homogeneous degree-$p$ polynomials
\begin{equation}
 g_0=\sigma_p(z_1,\ldots,z_{2p-1}),\qquad
 g_i=\sum_{j\in H\setminus\{i\}}x_{ij}c_{ij}\ (i\in H),
 \qquad g_{2p}=0,
\end{equation}
and $g_s=g_v-g_u$ for $s=(u,v)$. These are the explicit
polynomials from \cite[Theorem~3.2]{ESJac}, with a fixed maximum
choice for the auxiliary skew matrices.

For $\Delta_wh(x)=h(x+w)-h(x)$, their translations are
\begin{equation}\label{eq:odd-test-translation}
 \Delta_{w_s}g_s=\mu_s,
 \qquad \mu_s=0\ (s\ne(0,2p)),\qquad \mu_{(0,2p)}=1.
\end{equation}
Here is the complete check. An edge $i,j\in H$ changes $g_i$ and
$g_j$ by the same $c_{ij}$ and leaves all $z$ coordinates fixed.
An edge $(i,2p)$ changes only $z_i$, while $g_i$ is independent of
$z_i$. Translation by $w_{0i}$ increases all the oriented
$x_{ij}$ by one and also increases $z_i$ by one. The $c_{ij}$
in $g_i$ do not contain $z_i$, so its change is the row sum
\eqref{eq:odd-test-row-sum}, exactly the change of $g_0$.
Finally $w_{0,2p}$ decreases all $z_i$ by one. In the expansion
of $\sigma_p(z_1-1,\ldots,z_{2p-1}-1)$, the coefficient of
$\sigma_d(z)$ is
$(-1)^{p-d}\binom{2p-1-d}{p-d}$. For $1\le d<p$ it is
divisible by $p$, since the numerator contains $p$ and the
denominator $(p-d)!$ does not. The constant term is $-1$ modulo
$p$, because $\binom{2p-1}{p}\equiv1$. The last coefficient is
one. Thus the change of $g_0$ is $-1$, giving
\eqref{eq:odd-test-translation} also for the last edge.

The degree-$(p-1)$ part of that polynomial identity is
$D_{w_t}g_t=0$. Let $K_t=\ker(w_t:K_S\to k)$ and choose
$x\in K_S$ with $w_t(x)=1$, possible since each edge occurs in
a cycle. Expanding a homogeneous degree-$p$ polynomial in powers
of $x$, the derivative identity kills every power $x^j$ with
$1\le j<p$, as $j$ is a unit in $k$. It follows that
\begin{equation}\label{eq:odd-test-support}
 g_t=h_t+\mu_t x^p,\quad h_t\in\operatorname{Sym}^pK_t;
 \qquad
 D_{w_s}g_t\in\operatorname{Sym}^{p-1}K_t\text{ for every }s,
 \quad D_{w_t}g_t=0.
\end{equation}
The coefficient of $x^p$ is $g_t(w_t)=\mu_t$ by evaluating
\eqref{eq:odd-test-translation} at zero. Derivatives of $h_t$
still lie in the stated symmetric power, and the derivative of
$x^p$ is zero. This proves all of \eqref{eq:odd-test-support}.

For any free module, let
$\operatorname{Nm}_r:\operatorname{Sym}^rK\to\Gamma^rK$
be the tensor norm, the sum of all $r!$ permutations. On a
monomial of multiplicities $\alpha$ its coefficient in the
distinct-word basis is $\prod_j\alpha_j!$. Directly on monomials
one has the integral identity
\begin{equation}\label{eq:odd-norm-derivative}
 d_{\rm rel}\operatorname{Nm}_p(h)
 =\sum_s\operatorname{Nm}_{p-1}(D_{w_s}h)\otimes e_s.
\end{equation}
For example a multiplicity $\alpha_j$ is reduced once on both
sides, with coefficient $\alpha_j(\alpha_j-1)!$ times the other
factorials; expansion of the inclusion $K\to F$ supplies the
coordinate $w_s$. Thus the identity includes all repeated-variable
coefficients.

The pure $e_s^{\otimes p}$ coefficient of
$\operatorname{Nm}_p(h)\in\Gamma^pF$ is $p!h(w_s)$.
Equation~\eqref{eq:odd-gamma} therefore gives, integrally,
\begin{equation}\label{eq:odd-gamma-norm}
 \gamma_K\operatorname{Nm}_p(h)
 =(p-1)!\sum_s y_s h(w_s).
\end{equation}
Its reduction holds for every $h\in\operatorname{Sym}^pK_S$:
lift its coefficients to $R$ and use the displayed integral
identity. In particular no reduction of a Bockstein short exact
sequence is being used.

Let $\lambda_v:M\otimes k\to k$ be coordinate evaluation at
vertex $v$. For a terminal map $\theta:\Gamma^pK_S\to M\otimes k$,
define
\[
 \mathcal P_g(\theta)=
 \sum_{v=0}^{2p}\lambda_v\theta\operatorname{Nm}_p(g_v).
\]
The identities
$\sum_v\lambda_v(y_s)g_v=g_s$ and
\eqref{eq:odd-gamma-norm} give
\begin{equation}\label{eq:odd-nonzero-pairing}
 \mathcal P_g(\bar\gamma_K)
 =(p-1)!\sum_s g_s(w_s)
 =(p-1)!\sum_s\mu_s=-1\quad\text{in }k.
\end{equation}
The last equality is Wilson's congruence for the prime $p$.

Now take any natural $\bar\nu:T_1\otimes k\to F\otimes k$,
and write its terminal edge coefficients as linear forms
\[
 \bar\nu_S(a\otimes e_s)=\sum_t e_t A_{ts}(a),
 \qquad A_{ts}:\Gamma^{p-1}K_S\to k.
\]
If $s\ne t$, evaluate naturality on $I=S\setminus\{t\}$.
This contains $s$, and its output has zero $t$ coordinate. The
map $K_I\otimes k\to K_S\otimes k$ identifies its image with
$K_t$: both impose exactly that the $t$ coordinate be zero in
the kernel of the incidence map. Deleting one edge leaves the
complete graph connected, so the presentation still has the same
free quotient $M$, and this identification commutes with reduction.
Consequently
\begin{equation}\label{eq:odd-off-diagonal-support}
 A_{ts}|_{\Gamma^{p-1}K_t}=0\qquad(s\ne t).
\end{equation}
Using \eqref{eq:odd-norm-derivative} and collecting the vertex
coefficients yields
\begin{align*}
 \mathcal P_g(q\bar\nu d_{\rm rel})
 &=\sum_{s,t}A_{ts}\operatorname{Nm}_{p-1}(D_{w_s}g_t)\\
 &=0.
\end{align*}
For $s=t$ the derivative is zero; for $s\ne t$ it lies in
$\operatorname{Sym}^{p-1}K_t$ by \eqref{eq:odd-test-support},
and its norm is killed by \eqref{eq:odd-off-diagonal-support}.
This calculation annihilates the entire first Hom boundary after
the integral lift, rather than only a selected set of edge maps.

\begin{proof}[Proof of Theorem~\ref{thm:all-odd-prime-obstruction}]
If the integral class $\kappa_L$ were zero, the higher connecting
injections and Lemma~\ref{lem:odd-first-hom-lift} would give
\eqref{eq:odd-integral-boundary}. Reduce that equality of actual
natural maps modulo $p$. Its left side has pairing $-1$ by
\eqref{eq:odd-nonzero-pairing}; its right side has pairing zero
by the preceding calculation. This contradiction proves
$\kappa_L\ne0$ over $\Z_p$. The extension and both its endpoints
vanish at the empty edge set, so the exact upper-set
extension-by-zero adjunction identifies this Ext class with its
class on nonempty edge subsets. The lattice at each such subset
is the characteristic root lattice, with exactly its inclusion
maps. Lemma~\ref{lem:odd-formality-kappa} now proves nonformality
of its characteristic cochain diagram at $p$.
\end{proof}

\subsubsection{The geometric and index consequences in every dimension}

\begin{corollary}\label{cor:all-odd-prime-indices}
For a very general complex principally polarized abelian variety
of dimension $g\ge4$,
\[
 \prod_{\substack{p\text{ prime}\\ p\le g/2}}p
 \ \mid\ \sJ(A)\ \mid\ m(A)\ \mid\ (g-1)!.
\]
In particular the two indices are $2$ in dimensions four and five,
and $6$ in dimension six.
\end{corollary}
\begin{proof}
We verify every hypothesis of \cite[Theorem~9.13]{EGFSJac}. For
$g\ge2p$, realize $K_{g+1}$ by its oriented incidence roots in
$\operatorname{Aug}(\Z^{g+1})$. The $g$ edges to one fixed vertex
form an integral basis, so its rank is $g$. Its incidence matrix
is totally unimodular: in a square minor, expand along any column
with at most one nonzero entry; the possible entry is $0,1,-1$.
If every column has two nonzero entries, they are opposite, and
the row sum is zero, so the determinant is zero. Induction proves
the assertion also after deleting a vertex row. Thus the same
independent edge sets occur over every field, giving a regular
matroid with the required integral realization.

Choose $2p+1$ vertices and delete every other edge. Inclusion of
the nonempty edge subsets of this subgraph is an actual restriction of
indexing posets. Appending zero coordinates identifies
$\operatorname{Aug}(\Z^{2p+1})$ with its submodule in
$\operatorname{Aug}(\Z^{g+1})$, and on each such edge set
it identifies the two root lattices: they are generated by exactly
the same roots. These identifications commute with every arrow.
The characteristic cochain functor therefore identifies the
restricted cochain diagram with that of $K_{2p+1}$. Restriction
is exact and preserves a formality isomorphism. Theorem~
\ref{thm:all-odd-prime-obstruction} proves that $K_{g+1}$ is not
formal at $p$.

In \cite[Definition~9.9 and Problem~9.12, p.~58]{EGFSJac}, $d_{\rm form}(\mathcal R)$
is the least common multiple of the primes at which a regular
matroid $\mathcal R$ is not formal; $d_{\rm form}(g)$ is the least
common multiple over rank-$g$ regular matroids. The preceding
maps give
\[
 p\mid d_{\rm form}(M(K_{g+1}))\mid d_{\rm form}(g).
\]
Theorem~9.13 of \cite[p.~59]{EGFSJac} says that $d_{\rm form}(g)$
divides the least positive algebraic multiple of the minimal curve
class of a very general complex principally polarized $g$-fold,
which is $m(A)$. Its statement for curve classes applies to signed
integral cycles as well, since the divisible coefficient of each
irreducible curve remains divisible after any integer sum.
We obtain $p\mid m(A)$ for every odd prime $p\le g/2$.
For $p=2$, \cite[Theorem~1.1]{EGFSJac} gives evenness in
codimension $g-1$ for every $g\ge4$; this lies in its range
$2\le g-1\le g-1$.

The already proved integral divisibilities
$\sJ(A)\mid m(A)\mid\sJ(A)^2$ imply that every prime divisor
of $m(A)$ divides $\sJ(A)$. Thus the product of the distinct
primes in the stated range divides $\sJ(A)$. The Chow
intersection of $g-1$ theta divisors has class $(g-1)!\gamma_A$,
giving the factorial upper bound. Theorem~\ref{thm-jac-bounds}
gives $m(A)\mid2$ for $g=4,5$ and $m(A)\mid6$ for $g=6$.
The lower bounds just proved give equality; squarefreeness and
the index comparison give the same value of $\sJ(A)$.
All genericity statements here are over $\C$.
\end{proof}

\section{A single numerical cycle in dimensions two and three}
The general Poincar\'e-character criterion becomes a one-class numerical criterion in these dimensions because of the coprime bounds already proved.

For a smooth projective variety $X$, write $N^r(X)=\CH^r(X)/{\equiv_{\rm num}}$ with integral coefficients. This torsion-free group is regarded as a subgroup of its rationalization.

\begin{proposition}[The numerical surface-class criterion]\label{prop-jac-numerical}
Let $A$ have dimension $g\in\{2,3\}$ over an algebraically closed field of arbitrary characteristic. Put $X=A\times\widehat A$ and $P=c_1(\mathcal P_A)$. Then $A$ is a direct summand of a product of Jacobians if and only if
\[
 \frac{P^{2g-2}}{(2g-2)!}\in N^{2g-2}(X)
\]
inside $N^{2g-2}(X)_\Q$. Over $\C$ these conditions are also equivalent to integral algebraicity of the corresponding Betti class. The classes in question are $P^2/2$ for a surface and $P^4/24$ for a threefold.
\end{proposition}
\begin{proof}
First, $N^r(X)$ is a finite free abelian group. Its rationalization is finite-dimensional because numerical equivalence is coarser than any Weil-cohomological equivalence. Choose finitely many integral complementary cycles $b_1,\ldots,b_t$ whose intersection functionals span the rational dual. The map
\[
 N^r(X)\longrightarrow\Z^t,\qquad z\longmapsto(\deg(zb_j))_j
\]
is injective. A subgroup of $\Z^t$ is finite free, proving the assertion.

Suppose $A$ is a summand. Scavia--Suzuki's Poincar\'e-character criterion makes every component of $\ch(\mathcal P_A)$ algebraic with $\Z_\ell$ coefficients for every prime $\ell$ \cite[Theorem~1.2 and the following paragraph]{SSJac}. In characteristic $p$, their cycle map (1.2) explicitly includes the crystalline map from $\CH^r(X)\otimes\Z_p$. Apply this to $r=2g-2$. Pairing a representative with every $b_j$ agrees with pairing the rational numerical class $\gamma=P^r/r!$. The injectivity of the displayed intersection map after extension of scalars therefore gives
\[
 \gamma\in N^r(X)\otimes\Z_\ell\quad\text{for every prime }\ell.
\]
For $\ell=p$, compare the intersection values in the fraction field of $W(k)$; the cycle coefficients themselves already lie in $\Z_p$. A rational vector in a finite free lattice belongs to that lattice if and only if it belongs to every $\ell$-adic local lattice. Hence $\gamma\in N^r(X)$.

Conversely, let an integral cycle represent this numerical class. Intersect with $P$ to obtain an integral curve cycle of numerical class
\[
 (2g-1)\frac{P^{2g-1}}{(2g-1)!}.
\]
The Poincar\'e bundle on $X$ is unimodular. Lemma~\ref{lem-jac-matsusaka} gives $2g-1\in\JacIdeal(X)$ and hence in $\JacIdeal(A)$. Theorem~\ref{thm-jac-bounds} gives $2\in\JacIdeal(A)$ for $g=2$, or $6\in\JacIdeal(A)$ for $g=3$. Since $\gcd(3,2)=\gcd(5,6)=1$, these factorizations combine to factor the identity.

Over $\C$, a summand makes the whole Poincar\'e Chern character integrally algebraic by \cite[Theorem~1.1]{BdGFJac} and \cite[Theorem~1.4]{VoisinJac}. The reverse implication follows from the numerical implication just proved. No equality of numerical and homological equivalence for arbitrary cycles, nor a Tate conjecture, is used in the local-lattice argument.
\end{proof}

\section{Polarization arithmetic and special classes of varieties}
The uniform small-dimensional bounds turn prime-by-prime polarization constructions into retractions. This section keeps the local order and characteristic hypotheses explicit.

\begin{proposition}[Real multiplication and the polarization gcd]\label{prop-jac-rm}
Let $A$ have dimension $g$ over an algebraically closed field of characteristic zero. Suppose an order $\mathcal O$ in a totally real field $F$ of degree $g$ acts on $A$, and a polarization has Rosati involution fixing $F$ pointwise. Put $c=[\mathcal O_F:\mathcal O]$. Every prime dividing $\delta(A)$ divides $c$. In particular the full-order case gives $\delta(A)=1$.

The same assertions hold for ordinary abelian varieties in positive characteristic, including characteristic two. They also pass to any good reduction of the characteristic-zero variety, with the given order hypotheses at the primes being considered. Consequently an odd $c$ suffices for a surface to be a Jacobian-product summand, and $\gcd(c,6)=1$ suffices for a threefold.
\end{proposition}
\begin{proof}
The full-order characteristic-zero polarization assertion is already contained in Seveso's Theorem~A.11 \cite[p.~38]{SevesoJac}. We give the local form needed for the order refinement.

First work over $\C$, and put $\Lambda=H_1(A,\Z)$. Let $\mathcal P_{\mathcal O}$ be the lattice of integral alternating forms $E$ on $\Lambda$ satisfying
\[
 E(ax,y)=E(x,ay)\quad(a\in\mathcal O).
\]
These are finitely many integral linear equations, using an integral basis of the order, so localization identifies $\mathcal P_{\mathcal O}\otimes\Z_\ell$ with the lattice of locally balanced forms. Fix $\ell\nmid c$. Then $\mathcal O\otimes\Z_\ell=\mathcal O_F\otimes\Z_\ell$, a product of discrete valuation rings, and $\Lambda\otimes\Z_\ell$ is free of rank two over each factor. The balanced alternating forms identify with
\[
 \Hom_{\mathcal O_F\otimes\Z_\ell}
 \left(\bigwedge^2_{\mathcal O_F\otimes\Z_\ell}(\Lambda\otimes\Z_\ell),
       \mathfrak D_F^{-1}\otimes\Z_\ell\right),
\]
where $\mathfrak D_F^{-1}$ is the codifferent. A generator of this rank-one module gives a perfect $\Z_\ell$-pairing by the trace. In a basis it is
\[
 ((x_1,x_2),(y_1,y_2))\longmapsto
  \operatorname{Tr}_{F\otimes\Q_\ell/\Q_\ell}
       \bigl(b(x_1y_2-x_2y_1)\bigr),
\]
where $b$ generates the local codifferent. Its perfection is exactly trace duality.

Lift the reduction modulo $\ell$ of this form to some $E_1\in\mathcal P_{\mathcal O}$. Every real balanced form has Hodge type $(1,1)$: the real homology decomposes into the two-dimensional real spaces indexed by embeddings $F\hookrightarrow\R$, the complex structure preserves each space, and its determinant there is one. Let $E_0$ be the positive Riemann form of the given Rosati-compatible polarization. For a sufficiently large positive integer $N$, the form
\[
 E_1+\ell N E_0
\]
is positive and remains perfect modulo $\ell$. The Appell--Humbert theorem and positivity criterion produce an ample line bundle $L_\ell$ with this form \cite[Proposition~6.1 and proof, pp.~46--47]{MilneCMJac}. Its degree is prime to $\ell$, and $\deg\varphi_{L_\ell}=\chi(L_\ell)^2$ gives $\ell\nmid\chi(L_\ell)$. Thus no prime outside $c$ divides $\delta(A)$. This argument constructs a different polarization for each prime; it makes no simultaneous principal-polarization assertion.

Over an arbitrary algebraically closed characteristic-zero field, descend the variety, the finite set of endomorphisms and the polarization to a finitely generated subfield and embed it into $\C$. Each $L_\ell$ spreads over a scheme of finite type. A closed point of a suitable nonempty open subset preserves ampleness and Euler characteristic and has residue field finite over the subfield. Embedding it into the original algebraically closed field proves the same conclusion.

For good reduction, take finitely many line bundles needed for the claimed gcd, or one for each of the finitely many obstruction primes. After a finite extension of the discrete valuation ring, all are defined on the generic fibre of the abelian scheme. The total space is regular and hence locally factorial. The closure of a divisor representing a generic-fibre line bundle is therefore Cartier and extends the line bundle \cite[Tags 0AG0 and 0AGA]{StacksJac}. Euler characteristic is constant in a proper flat family \cite[Tag 0B9T]{StacksJac}. Their specializations need not be ample, but the definition of $\delta$ uses all line bundles and Lemma~\ref{lem-jac-delta} equates that gcd with the ample one. Thus the prime exclusions specialize.

If $A$ is ordinary in characteristic $p$, use the canonical lift over $W(k)$. Dwork--Ogus prove that homomorphisms lift uniquely, duality is preserved and every polarization lifts \cite[Theorem~1.4 and the following paragraphs, p.~115]{DworkOgusJac}. These statements include characteristic two; their odd-characteristic caveat concerns a converse crystalline characterization that is not used. Uniqueness preserves the order relations and $\lambda a=a^\vee\lambda$. The geometric generic fibre satisfies the characteristic-zero hypotheses. Specialization of the line bundles just constructed proves the ordinary assertion. Finally combine the prime support of $\delta(A)$ with Theorem~\ref{thm-jac-bounds}.
\end{proof}

Order enlargement has an explicit integral index. This gives a correction to the unrestricted prime-to-$t$ assertion in \cite[Lemma~A.10, pp.~37--38]{SevesoJac}.

\begin{proposition}[The degree of order enlargement]\label{prop-jac-order-saturation}
Let $A=V/\Lambda$ be a complex abelian variety with a faithful action of an order $\mathcal O$ in a number field $F$, and put
\[
 \Lambda^{\mathrm{sat}}=\mathcal O_F\Lambda,\qquad
 d_{\mathcal O}(A)=[\Lambda^{\mathrm{sat}}:\Lambda].
\]
The positive integer $d_{\mathcal O}(A)$ is the least degree of an $\mathcal O$-linear isogeny from $A$ to a complex abelian variety whose action extends to $\mathcal O_F$. It divides the degree of every such isogeny. For every positive integer $t$, an isogeny of this kind with degree prime to $t$ exists exactly when $\gcd(d_{\mathcal O}(A),t)=1$, equivalently when $\Lambda\otimes\Z_\ell$ is stable under $\mathcal O_F\otimes\Z_\ell$ for every prime $\ell\mid t$.
\end{proposition}
\begin{proof}
The action extends to $F$ on $V$. Clear the denominators of the actions of a $\Z$-basis of $\mathcal O_F$ in $\End(A)\otimes\Q$. For some positive integer $N$ this gives
\[
 \Lambda\subseteq\Lambda^{\mathrm{sat}}\subseteq N^{-1}\Lambda.
\]
Thus $\Lambda^{\mathrm{sat}}$ is a full lattice. The quotient $B=V/\Lambda^{\mathrm{sat}}$ is the quotient of $A$ by its finite subgroup $\Lambda^{\mathrm{sat}}/\Lambda$, so is an abelian variety. The natural isogeny $A\to B$ has degree $d_{\mathcal O}(A)$, and $\mathcal O_F$ acts on $B$.

Conversely, an $\mathcal O$-linear isogeny $f:A\to B'$ has an invertible complex-linear tangent map. Transporting the target lattice back by this map identifies $B'$ with $V/\Lambda'$ for a lattice $\Lambda'\supseteq\Lambda$, with $[\Lambda':\Lambda]=\deg f$. The transported $\mathcal O$ action agrees with the given one, hence its $\Q$-linear extension agrees on $F$. An extension to $\mathcal O_F$ therefore makes $\Lambda'$ stable under that same action. Consequently $\Lambda^{\mathrm{sat}}\subseteq\Lambda'$, and multiplicativity of lattice indices proves the divisibility. The natural quotient attains the least degree. Localization at each $\ell\mid t$ proves the final equivalence.
\end{proof}

For example, take $E=\C/(\Z+2i\Z)$ with $\mathcal O=\Z[2i]$ and $\mathcal O_F=\Z[i]$. A complex scalar preserving $\Z+2i\Z$ belongs to $\Z[2i]$, and every element of that order preserves the lattice, so $\End(E)=\mathcal O$. Here $\Lambda^{\mathrm{sat}}=\Z[i]$ and $d_{\mathcal O}(E)=2$. In particular no odd-degree $\mathcal O$-linear isogeny enlarges this action to $\Z[i]$: in any stable superlattice the class of $i$ has order two modulo $\Lambda$. This refutes the assertion of \cite[Lemma~A.10]{SevesoJac} for $t=2$. In its ideal argument, an invertible $\mathcal O$-ideal of norm prime to the conductor need not be $\mathcal O_F$-stable; the unit ideal already exhibits the failure. The full-order polarization statement used above is proved directly in Proposition~\ref{prop-jac-rm}; the example concerns the order-enlargement lemma.

The saturation obstruction can occur when the Jacobian index is already one.
For any complex elliptic curve $E$, let $A=E^2$ and let
$\mathcal O=\mathbf Z[\sqrt5]$ act by
$T=\left(\begin{smallmatrix}0&5\\1&0\end{smallmatrix}\right)$.
The product polarization with matrix $D=\operatorname{diag}(1,5)$ has
$DT=T^{\mathsf T}D$, so its Rosati involution fixes $\mathbf Q(\sqrt5)$.
For $\omega=(1+\sqrt5)/2$ the two columns of
$(I+T)/2$ have the same nonzero class $(1/2,1/2)$ modulo $\mathbf Z^2$.
Each of the two basis directions of $H_1(E,\mathbf Z)$ contributes one
such class; $\omega^2=\omega+1$ shows that this is already the saturated
lattice. Hence
\[
 \mathcal O_FH_1(A,\mathbf Z)/H_1(A,\mathbf Z)
 \simeq(\mathbf Z/2)^2,\qquad d_{\mathcal O}(A)=4.
\]
Proposition~\ref{prop-jac-order-saturation} therefore makes the degree of
every $\mathcal O$-linear maximal-order enlargement divisible by four.
Nevertheless $A=J(E)^2$ gives an identity factorization, and its product
principal polarization has Euler characteristic one; thus
$\sJ(A)=\delta(A)=1$.

\begin{corollary}[Complex multiplication]
A simple abelian surface or threefold in characteristic zero with endomorphism ring the full ring of integers of a CM field of degree $2\dim A$ is a direct summand of a product of Jacobians. The same conclusion holds for an endomorphism order locally maximal at two for a surface, or at two and three for a threefold, and for good reductions of these varieties.
\end{corollary}
\begin{proof}
A positive involution on the CM field is complex conjugation \cite[Proposition~1.39 and Corollary~1.40, pp.~20--21]{MilneCMJac}. Its real subfield is fixed by the Rosati involution. In the full-order case its integer ring acts, so Proposition~\ref{prop-jac-rm} applies. Local maximality of a CM order at a given rational prime implies local maximality of its intersection with the real subfield there. Apply the local version at the indicated primes and the good-reduction assertion.
\end{proof}

\begin{proposition}[Real multiplication in characteristic $p$]
Let $A$ have dimension $g$ over an algebraically closed field of characteristic $p>0$. Suppose $\mathcal O_F$ acts, where $F$ is totally real of degree $g$, and a polarization is $\mathcal O_F$-linear. Then $\delta(A)$ is a power of $p$. If
\begin{equation}\label{eq-jac-lie-condition}
 [\Lie(A)]=[\mathcal O_F\otimes_\Z k]
       \quad\text{in }G_0(\mathcal O_F\otimes_\Z k),
\end{equation}
then $\delta(A)=1$. This condition is automatic when $p$ is totally ramified in $F$.

For $g=2$ one has $\sJ(A)\mid p^{v_p(2)}$, and for $g=3$ one has $\sJ(A)\mid p^{v_p(6)}$. In particular these varieties split in the respective characteristics different from two and at least five. Under \eqref{eq-jac-lie-condition}, they split in every characteristic.
\end{proposition}
\begin{proof}
Yu proves that for every $\ell\ne p$ an abelian $\mathcal O_F$-variety has an $\mathcal O_F$-linear polarization of degree prime to $\ell$ \cite[Lemma~2.7, pp.~2117--2118]{YuHBJac}. Such a polarization has $\ell$-prime Euler characteristic, so no prime other than $p$ divides $\delta(A)$. Yu's Proposition~2.8, p.~2118, identifies \eqref{eq-jac-lie-condition} with existence of a compatible polarization of degree prime to $p$. The local-component reduction in that paper, p.~2109 and \S2.1, p.~2114, permits arbitrary splitting of $p$ in $F$. Thus the additional condition also excludes $p$ from $\delta(A)$.

If $p\mathcal O_F=\mathfrak p^g$, the algebra $R=\mathcal O_F\otimes k$ is Artinian local of length $g$ and residue field $k$. Every finite $R$-module has a composition series with factors $k$, so its class in $G_0(R)\cong\Z$ is its $k$-dimension. Both $R$ and $\Lie(A)$ have dimension $g$, proving the condition without assuming that the Lie module is free. The index conclusions now follow from Theorem~\ref{thm-jac-bounds} and $\sJ(A)\mid\delta(A)$ in dimensions at most three. Failure of \eqref{eq-jac-lie-condition} is not asserted to obstruct splitting.
\end{proof}

\begin{proposition}[Supersingular varieties]\label{prop-jac-supersingular}
For a supersingular abelian variety $A$ of dimension $g\ge1$ in characteristic $p$, one has
\[
 \sJ(A)\mid p^{v_p((2g-1)!)}.
\]
Every supersingular surface is a direct summand of a product of Jacobians. Every supersingular threefold in characteristic at least five is such a summand; in characteristics two and three its index divides two and three, respectively.
\end{proposition}
\begin{proof}
The unimodular Poincar\'e bundle on $A\times\widehat A$ and its integral intersection curve $P^{2g-1}$ give $(2g-1)!\in\JacIdeal(A)$ by Lemma~\ref{lem-jac-matsusaka}. This is the general factorial bound.

Yu's superspecial overmodule construction gives an isogeny $\varphi:A\to B$ with $B$ superspecial and kernel killed by a power $p^a$ \cite[Lemma~3.2 and proof, author p.~7, using Lemma~2.4, p.~5]{YuSuperJac}. Indeed the finite-length quotient of the corresponding Dieudonn\'e lattices is killed by such a power. Over an algebraically closed field $B$ is a product of supersingular elliptic curves, hence a product of Jacobians. Since $\varphi$ is a quotient by its kernel, there is $h:B\to A$ with $h\varphi=[p^a]$. Thus $p^a\in\JacIdeal(A)$, and the factorial bound proves the prime-support assertion.

For surfaces, Fu--Li's principal-polarization theorem includes characteristic two \cite[Proposition~6.1 and Lemma~6.2, pp.~184--185]{FuLiJac}; Oort--Ueno then gives a Jacobian or a product of elliptic curves. For threefolds, combine $p^a\in\JacIdeal(A)$ with $6\in\JacIdeal(A)$ from Theorem~\ref{thm-jac-bounds}. Their gcd is one for $p\ge5$ and divides the stated small prime otherwise. B\'ezout combines the two finite factorizations into the identity when the gcd is one. No descent of $A$ to a finite field, and no principal polarizability of every supersingular threefold, is assumed.
\end{proof}

\begin{proposition}[The supersingular crystalline cycle criterion]\label{prop-jac-supersingular-crystalline}
Let $A$ be a supersingular abelian variety of dimension $g\ge1$ over an algebraically closed field $k$ of characteristic $p>0$, and let $\mathcal P_A$ be its normalized Poincar\'e bundle. Write $W(k)$ for the Witt vectors and $F$ for absolute crystalline Frobenius. Then $\sJ(A)=1$ if and only if
\[
 r_A=\frac{c_1^{\mathrm{cris}}(\mathcal P_A)^{2g-1}}{(2g-1)!}
\]
lies in the image of
\[
 \mathrm{CH}_1(A\times\widehat A)\otimes\mathbf Z_p
 \longrightarrow
 H_{\mathrm{cris}}^{4g-2}(A\times\widehat A/W(k))^{F=p^{2g-1}}.
\]
These properties are also equivalent to algebraicity with $\mathbf Z_p$ coefficients of every component of $\operatorname{ch}(\mathcal P_A)$ in integral crystalline cohomology.
\end{proposition}
\begin{proof}
Put $Y=A\times\widehat A$ and $\theta=c_1(\mathcal P_A)$, so $\deg(\theta^{2g}/(2g)!)=(-1)^g$. Apply Scavia--Suzuki's Theorem~5.2 with $S=\{p\}$ \cite[pp.~15--16]{SSJac}. Its implication $(5)\Rightarrow(1)$ on $Y$, followed by the inclusion $i(a)=(a,0)$ and first projection $\pi:Y\to A$, gives homomorphisms
\[
 u:A\longrightarrow J,\qquad v:J\longrightarrow A,\qquad
 vu=[n],\quad p\nmid n,
\]
from algebraicity of $r_A$. Here $J$ is a finite product of Jacobians. The same conclusion follows from algebraicity of the full Chern character by clauses $(3)\Rightarrow(1)$ on $A$.

For completeness, the cycle-to-map step is explicit. The lattice
$N=\mathrm{CH}_1(Y)/\mathrm{num}$ embeds by divisor intersections into
$\operatorname{Hom}(\mathrm{NS}(Y),\mathbf Z)$ and is finite free.
A crystalline representative gives the rational numerical class
$q=\theta^{2g-1}/(2g-1)!$ in $N\otimes\mathbf Z_p$. The identity
\[
 (N\otimes\mathbf Q)\cap(N\otimes\mathbf Z_p)=N\otimes\mathbf Z_{(p)}
\]
therefore gives an integer $n$ prime to $p$ and a signed integral curve cycle
$\sum_i c_i(f_i)_*[C_i]$ numerically equal to $nq$.
Translate the normalized curves to send chosen base points to zero, let
$\bar f_i:J(C_i)\to Y$ be the induced homomorphisms, and let $\lambda_i$
be the canonical principal polarizations. Matsusaka's formula, with
$\varepsilon=(-1)^g$, is
\[
 \sum_i c_i\bar f_i\lambda_i^{-1}\widehat{\bar f_i}\varphi_\theta
 =[n\varepsilon]_Y
 \qquad\text{\cite[formulas (3.2)--(3.3), pp.~11--12]{SSJac}}.
\]
Thus $u_Y=(\varepsilon c_i\lambda_i^{-1}\widehat{\bar f_i}
\varphi_\theta)_i$ and $v_Y=\sum_i\bar f_i$ satisfy $v_Yu_Y=[n]_Y$;
take $u=u_Yi$ and $v=\pi v_Y$.

Proposition~\ref{prop-jac-supersingular} supplies
$\varphi:A\to B$ and $h:B\to A$ with $h\varphi=[p^a]$, where $B$ is a
product of supersingular elliptic curves. Choose integers $r,s$ with
$rn+sp^a=1$. The maps
\[
 (u,\varphi):A\longrightarrow J\times B,\qquad
 (x,y)\longmapsto r\,v(x)+s\,h(y)
\]
compose to $\operatorname{id}_A$.

Conversely, an actual retraction $u:A\to J$, $v:J\to A$ induces
$t=(u,\widehat v):A\times\widehat A\to J\times\widehat J$ with
$t^*\mathcal P_J\simeq\mathcal P_A$. Scavia--Suzuki's
Proposition~4.2(1) \cite[pp.~13--14]{SSJac} gives algebraic crystalline
Chern-character classes on $J\times\widehat J$; pullback gives every
component on $A\times\widehat A$, including $r_A$.
\end{proof}

\section{Curves in proper abelian subvarieties}\label{sec-jac-proper}
This section computes an exact subgroup of curve classes; the support condition is essential to the conclusion.

Let $A$ be simple over $\C$, of dimension $g=2$ or $3$, with $\End(A)=\Z$ and $\NS(A)=\Z\theta$. Suppose the primitive ample class has type $(1,d_2,\ldots,d_g)$, put $e=d_g$, and write
\[
 e=uv^2\quad(u\text{ squarefree}),\qquad
 \kappa(e)=uv=\prod_{\ell\mid e}\ell^{\lceil v_\ell(e)/2\rceil}.
\]
On $X=A\times\widehat A$, let $D,\widehat D$ be the primitive ample classes pulled back from the two factors, and let $P=c_1(\mathcal P_A)$. Let $\mathcal C_{\rm prop}(X)$ be the subgroup of $H^{4g-2}(X,\Z)$ generated by classes of curves contained in translates of proper abelian subvarieties. Write $\mathcal F_X$ for the integral cohomological Fourier isomorphism, followed by factor interchange $\widehat X=\widehat A\times A\cong X$.

\begin{proposition}[The exact proper-support lattice]\label{prop-jac-proper-lattice}
With these hypotheses and conventions,
\[
 \mathcal F_X\bigl(\mathcal C_{\rm prop}(X)\bigr)
   =\Z D\oplus\kappa(e)\Z P\oplus\Z\widehat D.
\]
The least positive $n$ with $n\mathcal R_A\in\mathcal C_{\rm prop}(X)$ is $\kappa(e)$.
\end{proposition}
\begin{proof}
Put $\lambda=\varphi_\theta$. The primitive dual polarization has homomorphism $\widehat\lambda=e\lambda^{-1}$: its elementary divisors are $(e/d_g,\ldots,e/d_1)$, and $d_1=1$. The product description of the N\'eron--Severi group gives
\[
 \NS(X)=\Z D\oplus\Z P\oplus\Z\widehat D.
\]
The homomorphism associated to $aD+bP+c\widehat D$ is
\[
 \begin{pmatrix}a\lambda&b\id_{\widehat A}\\
 b\id_A&c\widehat\lambda\end{pmatrix}.
\]
After a rational identification of the two factors, its scalar block determinant is $eac-b^2$. A nonzero class of homomorphism rank $g$ therefore satisfies
\begin{equation}\label{eq-jac-rank-one}
 eac=b^2.
\end{equation}

The integral cohomological Fourier isomorphism preserves the relevant integral Hodge classes \cite[Proposition~1, p.~241]{BeauvilleFourierJac}. For an abelian subvariety $i:B\hookrightarrow X$, the identity of Poincar\'e bundles
\[
 (i\times\id_{\widehat X})^*\mathcal P_X
   =(\id_B\times\widehat i)^*\mathcal P_B
\]
and the projection formula give $\mathcal F_X(i_*\alpha)=\widehat i^{\,*}\mathcal F_B(\alpha)$ before the factor interchange. This derivation applies to the inclusion itself, with no isogeny hypothesis. Translations act trivially on cohomology.

Because $A$ is simple and $X$ is isogenous to $A^2$, every positive-dimensional proper abelian subvariety of $X$ has dimension $g$. The Fourier transform of a curve on such a $B$ is an integral Hodge divisor class on $\widehat B$, hence algebraic by Lefschetz $(1,1)$. Its pullback has homomorphism rank at most $g$. A nonzero such class satisfies \eqref{eq-jac-rank-one}, which forces
\[
 2v_\ell(b)\ge v_\ell(e)
\]
at every prime dividing $e$; if $ac=0$, then $b=0$. Thus $\kappa(e)\mid b$. This proves the inclusion in the stated lattice.

For the opposite inclusion use the integral Hodge conjecture for curve classes on complex abelian varieties of dimension at most three. In dimension two it is Lefschetz $(1,1)$; in dimension three it is Grabowski's Corollary~3.1.9, with the principal-polarization reduction in Proposition~3.1.8 \cite[pp.~28--30]{GrabowskiJac}. Accordingly, every integral divisor class on the dual of such a variety is the Fourier transform of an integral curve cycle. Curves in the two factors of $X$ give the two diagonal generators.

The divisor class
\[
 E=D+\kappa(e)P+u\widehat D
\]
has a positive semidefinite Hermitian form of rank $g$, because $e\cdot u=\kappa(e)^2$. Let $q:X\to Y$ be the quotient by its connected kernel. Its alternating form has rational radical. On a complex torus $V/\Lambda$, quotienting $\Lambda$ by its intersection with this radical gives the quotient lattice; the integral alternating form descends to that lattice and becomes positive. Appell--Humbert gives an integral ample class $\eta$ on $Y$ with $E=q^*\eta$. In particular no isogeny degree is divided in this step.

Choose an integral curve cycle on $\widehat Y$ whose Fourier transform is $\eta$. The dual map $\widehat q:\widehat Y\hookrightarrow\widehat X$ is an inclusion. The same compatibility formula shows that its pushforward, after interchange, has Fourier class $E$, up to a sign absorbed in the cycle. Every component lies in a proper abelian subvariety. Subtract the two diagonal generators to obtain $\kappa(e)P$. This proves equality of the lattices. Finally
\[
 \mathcal F_X(\mathcal R_A)=(-1)^{g+1}P
\]
by \cite[Lemma~3.4, (6)]{BdGFJac}, so the least multiplier is exactly $\kappa(e)$.
\end{proof}

For example, $\kappa(2)=2$, $\kappa(3)=3$ and $\kappa(4)=2$. In the type-$(1,2)$ surface case, curves confined to proper abelian subvarieties therefore cannot supply an odd mixed scalar. This is a limitation on their support. Curves spanning $A\times\widehat A$ are outside the proposition. Likewise the integral curve theorem on an abelian threefold does not give the needed curve theorem on the sixfold $A\times\widehat A$.

\section{Divisors and semihomogeneous Chern classes}
Here the restriction is on how a cycle is constructed, and the calculation takes place in a specified subring of numerical cycles.

\begin{proposition}[Divisor products on a surface product]\label{prop-jac-divisor-products}
Let $A/\C$ be an abelian surface with $\End(A)=\Z$ and primitive polarization type $(1,d)$. On $A\times\widehat A$, the mixed scalars of integral combinations of products of three divisors form precisely $\gcd(6,d)\Z$.
\end{proposition}
\begin{proof}
The N\'eron--Severi group is generated by the two primitive polarization classes $D,\widehat D$ and $P$. In an integral exterior basis take
\[
 D=a_1a_2+d a_3a_4,\qquad
 \widehat D=d b_1b_2+b_3b_4,\qquad
 P=\sum_{i=1}^4 a_i b_i.
\]
Here products are exterior products. The only cubic monomials with bidegree $(3,3)$ are $P^3$ and $D\widehat D P$. Direct expansion gives
\[
 D\widehat D P=-d\frac{P^3}{6}.
\]
The normalized mixed coefficients are therefore $6$ and $-d$. All other cubic monomials have zero mixed coefficient, and these two monomials themselves are integral products of divisors. Their integer span is exactly the claimed ideal.
\end{proof}

\begin{lemma}[The Chern character on a torus]\label{lem-jac-torus-character}
For the real torus $T^n=(S^1)^n$, the topological Chern character identifies $K^0(T^n)$ with $H^{\mathrm{even}}(T^n,\Z)$ inside rational cohomology. In particular the Betti Chern character of a vector bundle on a complex abelian variety is integral.
\end{lemma}
\begin{proof}
Bott periodicity gives $K^0(S^1)=\Z$ and $K^1(S^1)=\Z u$, where $u$ is represented by the degree-one map to $U(1)$. Its odd Chern character is the positive generator $\eta\in H^1(S^1,\Z)$: the degree-one component is $(2\pi i)^{-1}z^{-1}dz$, which integrates to one, and there are no higher components on the circle. The torsion-free product theorem \cite[Theorem~2.7.15 and its K\"unneth corollary, pp.~112--113]{AtiyahJac}, applied successively to the circles, gives
\[
 K^*(T^n)=\bigwedge\nolimits_{\Z}(u_1,\ldots,u_n).
\]
Multiplicativity sends this integral exterior basis to the integral exterior basis in the $\eta_i$. Restricting to even degree proves the assertion. Forgetting the algebraic structure of a vector bundle preserves its rational Chern character, so the last assertion follows. This does not assert that each Chern-character component is an integral algebraic cycle class.
\end{proof}

A vector bundle $E$ on an abelian variety $X$ is \emph{semihomogeneous} if for every $x\in X$ there is $L_x\in\Pic^0(X)$ with $t_x^*E\cong E\otimes L_x$. Let $R_{\rm sh}$ denote the integral graded subring of the numerical Chow ring generated by the Chern classes of all such bundles.

\begin{proposition}[The semihomogeneous obstruction]\label{prop-jac-semihom}
Let $A/\C$ be an abelian surface with $\End(A)=\Z$ and a primitive type-$(1,2)$ polarization. On $X=A\times\widehat A$ one has $P^2/2\notin R_{\rm sh}^2$. Every class in $R_{\rm sh}^3$ has even mixed scalar. These assertions allow all ranks and semihomogeneous bundles that are not simple.
\end{proposition}
\begin{proof}
Write $\ell_1,\ell_2$ for the two primitive polarization classes $D,\widehat D$ of Proposition~\ref{prop-jac-divisor-products} with $d=2$. The six degree-two monomials in the order
\[
 (\ell_1^2,\ell_1P,\ell_1\ell_2,P^2,P\ell_2,\ell_2^2)
\]
are numerically independent: their intersection matrix is
\[
 \begin{pmatrix}
 0&0&0&0&0&16\\
 0&0&0&0&-8&0\\
 0&0&16&-8&0&0\\
 0&0&-8&24&0&0\\
 0&-8&0&0&0&0\\
 16&0&0&0&0&0
 \end{pmatrix},
\]
whose determinant is $5\,242\,880\ne0$. Thus extracting the coefficient of $P^2/2$ on their rational span is well defined on numerical cycles.

For any semihomogeneous bundle $E$ of rank $r>0$, put $D=c_1(E)/r=x\ell_1+y\ell_2+zP$. By Mukai's structure theorem in the full-bundle form \cite[Theorems~2.4 and~2.6, Lemma~2.9, pp.~6--7]{GKUWJac}, a simple semihomogeneous bundle is an isogeny pushforward of a line bundle and a general semihomogeneous bundle is a sum of simple bundles of the same slope tensored with unipotent bundles; hence
\[
 \ch(E)=r\exp(D),\qquad c_j(E)=\binom{r}{j}D^j.
\]
Use the integral exterior basis of Proposition~\ref{prop-jac-divisor-products} with $d=2$, and split its eight generators into the two blocks $(a_1,a_2,b_1,b_2)$ and $(a_3,a_4,b_3,b_4)$. The two parts of $D$ have coefficient patterns
\[
 (x,2y,z,z),\qquad(2x,y,z,z).
\]
Each block has top divided-square coefficient $q=2xy-z^2$. Thus its exponential has coefficient types $1,x,2y,z,q$ for the first block and $1,2x,y,z,q$ for the second. The blocks have disjoint variables, so every product of a coefficient of one block and a coefficient of the other occurs as an exterior coefficient with no cancellation. Lemma~\ref{lem-jac-torus-character} consequently gives
\begin{equation}\label{eq-jac-torus-coefficients}
 rxy,\quad rxz,\quad ryz,\quad rz^2,\quad rzq\in\Z.
\end{equation}

Suppose $v_2(z)=w<0$, and put $u=v_2(x)$, $v=v_2(y)$, $t=v_2(q)$, allowing $+\infty$ for a zero. The two smallest coefficient valuations are
\[
 m_1=\min(0,u,v+1,w,t),\qquad
 m_2=\min(0,u+1,v,w,t).
\]
They satisfy $m_i\le w$. If both equalled $w$, then $u,v\ge w$ and $t\ge w$. But $v_2(2xy)\ge2w+1$ and $v_2(z^2)=2w$, so $t=2w<w$, a contradiction. Hence $m_1+m_2\le2w-1$. A product of coefficients attaining these minima occurs in $\exp(D)$, and its integrality after multiplication by $r$ forces
\[
 v_2(r)\ge-2w+1.
\]
Together with \eqref{eq-jac-torus-coefficients}, this proves
\begin{equation}\label{eq-jac-torus-even}
 r(r-1)z^2\in2\Z.
\end{equation}
Indeed odd $r$ supplies the factor two through $r-1$; even $r$ with $v_2(z)\ge0$ supplies it through $r$ since $rz^2\in\Z$; the remaining case is the inequality just proved.

The coefficient of $P^2/2$ in $c_2(E)$ is $r(r-1)z^2$, and that coordinate in a product of integral divisors is twice an integer. Equation~\eqref{eq-jac-torus-even} therefore excludes $P^2/2$ from $R_{\rm sh}^2$.

Write $m$ for the mixed scalar of a curve class. The exterior calculation gives $m(\gamma)=\frac14\int_X\gamma P$, since $\int_XP^4=24$ and the pure components pair trivially with $P$. Consequently
\[
 m(c_3(E))=-r(r-1)(r-2)zq=-(r-1)(r-2)(rzq)
\]
is even by \eqref{eq-jac-torus-coefficients}. For an integral divisor $H=A\ell_1+B\ell_2+CP$, the same calculation gives
\[
 m(Hc_2(E))=(r-1)\bigl[-2A(ryz)-2B(rxz)
                 +C(3rz^2-2rxy)\bigr],
\]
every term of which is even by \eqref{eq-jac-torus-coefficients} and \eqref{eq-jac-torus-even}. Products of three divisors have even mixed scalar by Proposition~\ref{prop-jac-divisor-products}. These exhaust the generators of $R_{\rm sh}^3$ and complete the proof.
\end{proof}

\begin{corollary}[Virtual semihomogeneous constructions]
The same restrictions apply to Chern polynomials of virtual classes generated additively by semihomogeneous bundles. In particular they apply to the partial Fourier transform of $I_\Delta\otimes p_2^*L$ for an ample line bundle $L$ on $A$, where $p_2$ is the projection to the transformed factor.
\end{corollary}
\begin{proof}
The inverse of a total Chern class has components that are integral polynomials in its components. Therefore every Chern class of an integral virtual combination lies in the same ring. The ideal-sheaf exact sequence gives, in integral $K_0(A\times\widehat A)$,
\[
 [\Phi_x(I_\Delta\otimes L_x)]
   =[p_{\widehat A}^*\Phi(L)]-[p_A^*L\otimes\mathcal P_A].
\]
The second term is a line bundle. The Fourier transform of ample $L$ is a vector bundle and its pullback along $\lambda_L$ is $H^0(A,L)\otimes L^{-1}$, by the theorem of the square and the vanishing of the higher cohomology of $L\otimes\xi$. It is consequently semihomogeneous, as is its pullback from $\widehat A$. Proposition~\ref{prop-jac-semihom} applies. This argument does not place an arbitrary Fourier--Mukai kernel in the semihomogeneous subring.
\end{proof}

\section{The surface correspondence formula}\label{sec-jac-parity-proof}
This section proves Theorem~\ref{thm-jac-parity} and identifies a geometric construction on which its parity test vanishes.

\begin{proof}[Proof of Theorem~\ref{thm-jac-parity}]
The scalar $t$ is a rational eigenvalue of an integral endomorphism of $H^1(A,\Z)$, so it is an integer. The same reasoning makes $s$ an integer on the transcendental part. The scalar $n$ is integral because the correspondence preserves the integral lattice and $\ell$ is primitive. There are no rational Hodge maps between $T(A)_\Q$ and $\Q\ell$: one direction would supply a rational Hodge class in $T(A)$, contrary to $\NS(A)=\Z\ell$, and the other follows by polarized duality.

The lattice $H^2(A,\Z)$ is unimodular and $\ell^2=4$. Choose $w$ with $(w,\ell)=1$. The rational eigenspace decomposition gives
\[
 Z^*w-sw=\frac{n-s}{4}\ell.
\]
The left side is integral, so primitivity of $\ell$ proves $4\mid n-s$. If $\Delta_{22}$ denotes the middle component of the diagonal, the corresponding cohomological components are
\begin{equation}\label{eq-jac-parity-components}
 [Z]_{22}=s\Delta_{22}+\frac{n-s}{4}\ell\boxtimes\ell,
 \qquad [Z]_{13}=t\Delta_{13}.
\end{equation}
This identity does not assert separate algebraicity of either projector.

Use the integral $K$-class of the sum of structure sheaves of a representative of $Z$, and partially transform it as in Lemma~\ref{lem-jac-chern-extraction}. Write its transform as $E_Z$. The Chern character of the initial class vanishes in degrees zero and one and has degree-two term $[Z]$. The transform sends $(a,b)$ to $(a,4-b)$, so its first Chern class has the form
\[
 c_1(E_Z)=a\ell_1+tP\quad(a\in\Z).
\]
In particular it has no term from the second factor. The normalized Fourier identities are
\[
 \mathcal F_x(\Delta_{13})=P,
 \quad \mathcal F_x(\Delta_{22})=P^2/2,
 \quad \mathcal F_x(\ell)=-\widehat\ell.
\]
The first two follow from the diagonal calculation in Lemma~\ref{lem-jac-chern-extraction}; the last follows by integrating the elementary exterior form of type $(1,2)$. Hence \eqref{eq-jac-parity-components} gives
\[
 \bigl(\ch_2(E_Z)\bigr)_{22}
  =s\frac{P^2}{2}-\frac{n-s}{4}\ell_1\ell_2.
\]
Using $c_2=(c_1^2-2\ch_2)/2$, we obtain
\begin{equation}
 \bigl(c_2(E_Z)\bigr)_{22}
   =\frac{t^2-s}{2}P^2+\frac{n-s}{4}\ell_1\ell_2.
\end{equation}
All omitted components have unequal factor degrees. Intersecting them with $P$ cannot create degree $(3,3)$.

The integral curve cycle $z_Z=c_2(E_Z)P$ therefore has mixed component
\[
 \frac{t^2-s}{2}P^3+\frac{n-s}{4}\ell_1\ell_2P
 =\left(3(t^2-s)-\frac{n-s}{2}\right)\frac{P^3}{6},
\]
where Proposition~\ref{prop-jac-divisor-products} with $d=2$ gives $\ell_1\ell_2P=-P^3/3$. Lemma~\ref{lem-jac-mixed} gives the stated integral homomorphism. Since $4\mid n-s$ and $t^2\equiv t\pmod2$, its scalar has parity $t-s$.

For the existence criterion, the same formula produces the necessary factor two internally: for $Z_0=\ell\boxtimes\ell$, one has $(t,s,n)=(0,0,4)$ and $m_{Z_0}=-2$. An odd $m_Z$, together with this even factorization, gives $1\in\JacIdeal(A)$ by B\'ezout. Conversely a summand has an integral first projector by Theorem~\ref{thm-jac-split}; it has $(t,s,n)=(1,0,0)$ and the required odd difference. This proves every assertion without assuming the bound of Theorem~\ref{thm-jac-bounds} in this restricted type.
\end{proof}

The examples $Z=\Delta$, $Z=-\Delta$ and $Z=\ell\boxtimes\ell$ give respectively $m_Z=0,6,-2$. The first example reflects $c_2(\mathcal P_A)=0$. The second reflects the nonzero higher Chern classes of the negative of a line-bundle class in $K_0$. For the first-projector class, this $Pc_2$ construction gives scalar three, whereas $c_3$ gives scalar one in the proof of Theorem~\ref{thm-jac-split}. These examples distinguish the two integral constructions.

\begin{proposition}[Residual correspondences over a rational surface]\label{prop-jac-residual}
In the hypotheses of Theorem~\ref{thm-jac-parity}, let $\pi:S\to A$ be a composition of blowups and let $\gamma:S\to Y$ be a finite generically separable morphism to a smooth projective surface with $H^1(Y,\Q)=0$ and divisor-generated $H^2(Y,\Q)$. Let $W$ be the residual cycle in
\[
 [S\times_Y S]=[\Delta_S]+[W],
\]
with its cycle multiplicities. The pushforward of $W$ to $A\times A$ has $t=s=-1$. Its partial-Fourier curve in Theorem~\ref{thm-jac-parity} has even scalar. The same parity conclusion holds for integral sums of such correspondences, graphs of multiplication maps and exterior products of divisors.
\end{proposition}
\begin{proof}
The fibre-product correspondence acts by $\gamma^*\gamma_*$. The residual cycle therefore acts by $\gamma^*\gamma_*-\id$. On $H^1(S)$ the first term vanishes because $H^1(Y)=0$. On the transcendental part of $H^2(S)$ it also vanishes: the pushforward is a Hodge morphism to a divisor-generated Hodge structure, while the transcendental part has no rational $(1,1)$ quotient. Blowups preserve $H^1$ and the transcendental part, and $\pi_*\pi^*$ is the identity there. Thus the pushed correspondence has the claimed scalars.

The difference $t-s$ is additive. For multiplication by an integer $a$, its graph in either correspondence convention has the relevant scalar powers of $a$ in degrees one and two; these have the same parity. Exterior divisor products have $t=s=0$. Every listed generator therefore has even difference, and Theorem~\ref{thm-jac-parity} gives the conclusion.
\end{proof}

Bastianelli, Pirola and Stoppino's construction has exactly this residual description: their resolved abelian surface maps with degree three to the rational ruled surface $\mathbb F_3$ \cite[Proposition~4.5 and \S5, (5.1), author pp.~16--18]{BPSJac}. Proposition~\ref{prop-jac-residual} applies to that correspondence. Its Albanese image alone would not justify the conclusion; the trace-minus-diagonal action is the reason. No statement about every full-span surface or every Fourier transform follows.

\section{A principally polarized product that is not a Jacobian}
The type-$(1,2)$ surface product has a natural principal polarization, but this does not provide a genus-four Jacobian retraction. The following strengthens the polarized exclusion to the unpolarized product under its endomorphism hypothesis.

\begin{proposition}[The type-$(1,2)$ product]
Let $(A,L)$ be a complex abelian surface of type $(1,2)$, put $\lambda=\varphi_L$, and normalize the primitive dual polarization by $\widehat\lambda\lambda=[2]$. The homomorphism
\[
 \Lambda=\begin{pmatrix}\lambda&1\\1&\widehat\lambda\end{pmatrix}
 :A\times\widehat A\longrightarrow\widehat A\times A
\]
is a principal polarization, and the polarized variety is not a Jacobian of a smooth genus-four curve. If $\End(A)=\Z$, every principal polarization on $A\times\widehat A$ is equivalent to $\Lambda$ under an automorphism. Thus in that case the unpolarized product is not a genus-four Jacobian.
\end{proposition}
\begin{proof}
The inverse of $\Lambda$ is the integral matrix
\[
 \begin{pmatrix}\widehat\lambda&-1\\-1&\lambda\end{pmatrix}.
\]
To verify positivity pull back by $j=1_A\times\lambda:A^2\to A\times\widehat A$. The resulting scalar matrix relative to $\lambda$ is
\[
 M_0=\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
It represents $m^*L\otimes p_2^*L$, which is ample since $(a,b)\mapsto(a+b,b)$ is an automorphism. Ampleness descends along the finite surjection $j$, so $\Lambda$ is principal. Its restriction to $A\times0$ has type $(1,2)$. Bor\'owka's exclusion theorem says precisely that such a polarized fourfold cannot be a smooth Jacobian \cite[Corollary~2(1), p.~1540, with proof on p.~1541]{BorowkaJac}.

Assume now $\End(A)=\Z$. Rational symmetric homomorphisms $A\to\widehat A$ form a line. Integral symmetric homomorphisms identify with $\NS(A)$ over $\C$, so the primitive polarization generates that group. The dual polarization is primitive too: divisibility by an integer $k>1$ would make its Euler characteristic two divisible by $k^2$. Thus
\[
 \Hom(A,\widehat A)=\Z\lambda,\qquad
 \Hom(\widehat A,A)=\Z\widehat\lambda,
 \qquad\End(\widehat A)=\Z.
\]
Every polarization on $X$ consequently has a matrix
\[
 \Lambda_{a,b,c}=\begin{pmatrix}a\lambda&b\\b&c\widehat\lambda\end{pmatrix},
 \qquad a,b,c\in\Z.
\]
Its pullback by $j$ has positive definite binary matrix $M=\left(\begin{smallmatrix}a&b\\b&2c\end{smallmatrix}\right)$. The degree formula gives
\[
 16(\det M)^4=(\deg j)^2\deg\Lambda_{a,b,c}.
\]
Since $\deg j=4$, principality forces $\det M=2ac-b^2=1$, with the positive sign selected by definiteness. Then $b$ is odd; reduction modulo eight gives $ac\equiv1\pmod4$, so $a,c$ are odd too. In particular $M\bmod2=M_0\bmod2$.

Every positive definite integral unimodular binary form is isometric to the identity form. To check this directly, choose a shortest primitive vector of squared length $k$, extend it to a basis, and reduce the inner product $d$ with the second vector to $|d|\le k/2$. If its other squared length is $c'$, minimality gives $c'\ge k$, whence
\[
 1=kc'-d^2\ge3k^2/4.
\]
Therefore $k=1$, then $d=0$ and $c'=1$. It follows that some $G\in\mathrm{GL}_2(\Z)$ has $G^tMG=M_0$.

The common form modulo two has a unique nonzero isotropic vector, $(0,1)$. The second column of $G$ is consequently congruent to $(0,1)$, so write
\[
 G=\begin{pmatrix}u&2v\\w&z\end{pmatrix},\qquad
 U=\begin{pmatrix}u&v\widehat\lambda\\w\lambda&z\end{pmatrix}.
\]
Then $Uj=jG$. Since $uz-2vw=\pm1$, the adjugate formula gives an integral inverse for $U$. The equality of pulled-back polarizations and injectivity of isogeny pullback on N\'eron--Severi groups give $U^*\Lambda_{a,b,c}=\Lambda$. Every principal polarization is therefore equivalent to the excluded one. An unpolarized isomorphism to a Jacobian would pull its canonical principal polarization back to one of them, a contradiction.
\end{proof}

This proposition excludes a genus-four realization of the particular product. It gives no obstruction to a retraction of $A$ through Jacobians of larger dimension. Its role is to locate a failed construction within the remaining integral question.

\section{What remains open}\label{sec-jac-open}
Theorem~\ref{thm-jac-split} equates three properties of a complex abelian variety. It does not make them automatic. For an abelian surface with even $\delta(A)$, the uniform bound leaves $\sJ(A)\in\{1,2\}$. For a threefold with $\gcd(\delta(A),6)>1$, it leaves the corresponding divisors of six. A general type-$(1,2)$ complex surface with endomorphism ring $\Z$, and the nonprincipal threefold types $(1,1,3)$ and $(1,2,2)$, still require an existence or nonexistence argument for the relevant integral cycle.

In dimensions two and three, Proposition~\ref{prop-jac-numerical} identifies the unresolved existence problem with numerical integrality of $P^2/2$ or $P^4/24$ on the product with the dual. In the narrower surface scope of Theorem~\ref{thm-jac-parity}, it is also the existence of a correspondence with odd $t-s$. Neither a rational Fourier isometry nor an \emph{\'etale}-motivic integral projector supplies that ordinary Chow cycle.

\paragraph{The integral Hodge question and a dense positive locus.}
The first two open cases have an exact formulation in the published
integral Hodge problem. By \cite[Theorem~1.1(i),(iii)]{BdGFJac},
algebraicity of $\mathcal R_A$ is equivalent to the integral Hodge
conjecture for one-cycles on $A\times\widehat A$.
Theorem~\ref{thm-jac-split} therefore gives
\[
 \sJ(A)=1
 \quad\Longleftrightarrow\quad
 H^{4g-2}(A\times\widehat A,\Z)\cap H^{2g-1,2g-1}
   =\cl\bigl(\CH_1(A\times\widehat A)\bigr).
\]
Both implications use the integral maps in that theorem: an algebraic
$\mathcal R_A$ gives a retraction through the Jacobians of the normalizations
of its signed curve components, and a retraction makes $\mathcal R_A$
algebraic. Thus the surface and threefold questions above are precisely
the integral Hodge question on their indicated products with the dual.

The proof of \cite[Theorem~1.3, \S4.2]{BdGFJac} constructs, in every
polarization-type moduli space, an analytically dense locus on which
$\mathcal R_A$ is algebraic. Consequently $\sJ(A)=1$ on that locus.
Its explicit starting set $X'$ is a Hecke orbit of products of elliptic
curves. For $g>1$, an isogeny
$\phi:A\to E_1\times\cdots\times E_g$ gives the rational endomorphism
$e=\phi^{-1}\operatorname{pr}_1\phi$, where $\operatorname{pr}_1$ is the
projection followed by inclusion of the first factor. It satisfies
$e^2=e$ and has rank one on the tangent space, so $e\ne0,1$.
Since $\Q$ has only the idempotents zero and one, these points of $X'$
have $\End(A)\ne\Z$. The cited proof enlarges $X'$ to algebraic
cycle loci $X$; the displayed idempotent argument concerns $X'$.
The question for a general type-$(1,2)$ surface with $\End(A)=\Z$
remains the integral Hodge question just displayed.

\paragraph{The motivic Fourier factor two.}
Moonen and Polishchuk's motivic integral Fourier transform is required
to satisfy the identities in \cite[Definition~3.4]{MPJac}.
For an elliptic curve their criterion is
$d\Delta_e=0$ in $\CH_1(E^3)$
\cite[Theorem~3.11]{MPJac}. The following explicit calculation locates
that condition relative to the index here.
Take
\[
 E:y^2=x^3-x,\qquad e=\infty,\qquad O=(0,0),\qquad
 \alpha(x,y)=(-x,iy),\qquad f(a,b)=(a,\alpha(a),b).
\]
For each nonempty $I\subset\{1,2,3\}$, let $Z_I\subset E^3$ have
equal moving coordinates in the positions in $I$ and coordinate $e$
elsewhere. Thus
$\Delta_e=Z_{123}-Z_{12}-Z_{13}-Z_{23}+Z_1+Z_2+Z_3$.
The refined pullbacks of these seven cycles, in this order, are
\[
 [(O,O)]+[(e,e)],\quad [(O,e)]+[(e,e)],\quad
 [(e,e)],\quad [(e,e)],\quad [(e,e)],\quad [(e,e)],\quad 0.
\]
Indeed, $\alpha$ has precisely the two fixed points $O,e$, with
derivative $i\ne1$, so the first six intersections are transverse.
The seventh cycle lies in $\Gamma_\alpha\times E$; the excess normal
line is trivial because $T_E$ is trivial, giving its zero pullback.
Taking the alternating sum and then the second projection gives
\[
 (\operatorname{pr}_2)_*f^!\Delta_e=[O]-[e]\ne0.
\]
The divisor of $x$ is $2[O]-2[e]$, and the Abel isomorphism
$E\to\Pic^0(E)$ takes the nonzero point $O$ to $[O]-[e]$.
This class has exact order two, as in
\cite[Remark~2.6]{MPJac}. Proposition~2.5 of the same source gives
$2\Delta_e=0$. Since
$H^4(E^3,\Z)=\bigwedge^4\Z^6$ is torsion-free, the cycle-class
map sends $\Delta_e$ to zero.
On the other hand, $E=J(E)$ and its identity homomorphism give
$\sJ(E)=1$. Hence index one holds in this example while the factor-one
motivic Fourier identities fail. The explicit cycle-class map and
the identity factorization give the comparison; this factor-two
example supplies no nontrivial value of $\sJ(E)$.

The restrictions proved here explain why some constructions cannot settle the question. Curves supported in proper abelian subvarieties have the exact divisibility of Proposition~\ref{prop-jac-proper-lattice}. Divisor products and semihomogeneous Chern classes have the divisibility of Propositions~\ref{prop-jac-divisor-products} and~\ref{prop-jac-semihom}. The specified residual fibre products have even parity. These are restrictions on their stated classes of constructions. They do not cover arbitrary curves, arbitrary bundles, or arbitrary algebraic correspondences.

The real-multiplication results depend on their order hypotheses. Proposition~\ref{prop-jac-rm} makes no conclusion about $\delta(A)$ at a prime where the acting order is nonmaximal. The characteristic-$p$ result retains its Lie condition for the assertion $\delta(A)=1$. For arbitrary supersingular threefolds in characteristics two and three, the bounds of Proposition~\ref{prop-jac-supersingular} alone still leave the possibility of a nontrivial index.
For the supersingular threefolds in characteristics two and three,
Proposition~\ref{prop-jac-supersingular-crystalline} identifies the
remaining question with the displayed integral crystalline cycle problem;
it supplies no universal representative or nonexistence result.

Grothendieck's first integral question on the same sheet concerns an inverse to the Albanese pullback for an arbitrary variety. Voisin's counterexample \cite[Theorem~1.4 and Lemma~1.5]{VoisinCHZeroJac} shows why its negative answer is separate from the abelian-variety criterion proved here. The conclusion for his second question is exact in the abelian-variety case: its least integral multiplier is the Jacobian index, with the known positive and negative cases stated in Theorems~\ref{thm-jac-bounds} and~\ref{thm-jac-minimal-index}.

{\raggedright

}

\end{document}